%% file: high.tex
\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{High moments and precise deviations of random multiplicative sums}
\newcommand{\TitleLines}{High moments and precise deviations\\[.12em] of random multiplicative sums}
\newcommand{\ShortTitle}{High moments and precise deviations}
\input{style.tex}

\newcommand{\Qt}{\mathbb Q}
\newcommand{\Et}{\mathbb E}

\newcommand{\bH}{\mathcal H}
\newcommand{\bJ}{\mathcal J}
\newcommand{\bM}{\mathcal M}

\newcommand{\bI}{\mathcal I}

\newcommand{\whr}{\widehat\rho}
\newcommand{\wh}{\widehat}
\newcommand{\wt}{\widetilde}

\newcommand{\GN}{\Phi}
\newcommand{\rd}{\mathrm R}
\newcommand{\st}{\mathrm S}
\newcommand{\gn}{\gamma_{\rm E}}
\newcommand{\CLT}{\Longrightarrow}

\newcommand{\ol}{\overline}

\DeclareMathOperator{\dist}{dist}

\begin{document}
\frontmatterRMF
\begin{abstract}
Let \(f\) be a Steinhaus or Rademacher random multiplicative
function, supported in the latter case on the squarefree integers.
We give asymptotic formulas with leading constants for the
absolute moments of \(\sum_{n\le X}f(n)\) of every fixed real
order \(2q>2\). The formulas include the transition at the golden
ratio in the Rademacher model and describe the crossover for
orders tending to this value. We also obtain precise probabilities
at levels \(\sqrt X(\log X)^c\), uniformly for \(c\) in compact
subsets of \((0,\infty)\).
For signs there is an interval of exponents with a common power
law and a normal transition at each end. The results include
the one-sided sums and the maxima after division by the square
root of the running cutoff. Conditional on a large terminal
value we describe the nearby sums and, for signs, the distance
to the last observation on the opposite side or at zero.
On the time scale given by this distance an oscillating
path has a limiting cosine profile.
We prove that, at high moments,
the contributions of long frequency intervals add with a
power saving in the interval length. The proof estimates a
product of two maxima by revealing the primes in increasing
order. It reduces the constants in both models to functionals
of Gaussian integrals.
\end{abstract}
\begingroup\small\linespread{.96}\selectfont
\tableofcontents
\endgroup
\input{results.tex}
\input{constants.tex}
\input{products.tex}
\input{weighted.tex}
\input{add.tex}
\input{fourier.tex}
\input{regular.tex}
\input{origin.tex}
\input{local.tex}
\input{probabilities.tex}
\input{shape.tex}
\input{integers.tex}
\section*{AI assistance and verification}
OpenAI Codex (GPT-6) developed the arguments, prepared the text
and conducted the literature searches. The same system wrote
and checked a Lean formalization of the finite kernel versions
of \eqref{eq:weighted} and \eqref{eq:WD} for nonnegative inputs
and finite families. The analytic estimates and asymptotic
results rely on the written proofs. No independent review is
claimed.
\phantomsection\addcontentsline{toc}{section}{References}\input{references.tex}
\end{document}

%% file: style.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

%% file: results.tex
\section{Two third moments}\label{sec:main}

Let \(f(p)\) be independent fair signs at the primes and put
\[
  f(n)=\mu^2(n)\prod_{p\mid n} f(p),\qquad
  S(x)=\frac{1}{\sqrt x}\sum_{n\le x}f(n),\qquad x\ge1 .
\]
Here \(\mu\) is the M\"obius function. The third moment of \(S(X)\)
tends to the positive constant
\begin{equation}\label{eq:third}
              4\prod_p(1-1/p)^3(1+3/p).
\end{equation}
Indeed, for three squarefree integers to have a square product
they must be of the form \(ab,ac,bc\) with \(a,b,c\) squarefree
and pairwise coprime. The factor 4 is the volume of
\(xy,xz,yz\le1\) in the positive octant. We give the count in
Section~\ref{sec:integers}. The existence of the asymptotic is
part of the integer moment theorem of Harper, Nikeghbali and
Radziwi\l\l\ \cite[Theorem 4]{HNR}.

What is the third \emph{absolute} moment? Harper
\cite[Theorem 2]{Har2} showed that it grows as
\((\log X)^{1/4}\) up to constant factors. We will obtain a constant
\(c>0\) such that
\[
      \EE |S(X)|^3\sim c(\log X)^{1/4}.
\]
Each of the two signs contributes half of this main term. More
generally, the mechanism giving \eqref{eq:third} describes the
leading absolute moments only above an order strictly between
three and four. At the dividing order a whole range of frequencies
contributes. We compute the constants on both sides and through
the transition.

\subsection{The models and the observations}

We call the model just defined Rademacher. In the Steinhaus
model \(f(p)\) are independent and uniform on the complex unit
circle, and \(f\) is extended completely multiplicatively.
The notation \(S(x)\) is the same. In particular \(f(1)=1\) in
both models. All logarithms are natural. Write
\[
  L=\log X,\quad \ell=\log L,\quad r=2q,\quad
  a=q(q-1),\quad q_0=\frac{1+\sqrt5}{2},\quad
  \kappa=q_0-\tfrac12 .
\]
We take \(X\) real tending to infinity. Thus \(q_0\) is the
positive solution of \(a=1\).

Write \(S_X(u)=S(X^u)\) for \(0\le u\le1\). We allow observations
\(\Psi\) of a bounded path \(z\) on this interval of the form
\begin{equation}\label{eq:tests}
 \Psi(z)=
 \begin{cases}
  F(z(1),\sup |z|),&\text{Steinhaus},\\
  F(z(1),\sup z_+,\sup(-z)_+),&\text{Rademacher}.
 \end{cases}
\end{equation}
Here \(x_+=\max(x,0)\), and \(F\) is a fixed nonnegative
Lipschitz function homogeneous of degree one under positive
scaling. In particular \(\Psi(S_X)\) can be the modulus at \(X\)
or its maximum over all cutoffs up to \(X\). For signs it can be
the positive or negative part at \(X\), or the maximum of either.
We put \(T_X=\Psi(S_X)\). All suprema of paths below are taken
in the ordinary supremum norm, with the values at jumps retained.

\subsection{Asymptotic moments}

Define
\[
  b_q(L)=
       \begin{cases}
        (L^{a-1}-1)/(a-1),& a\ne1,\\
        \ell,& a=1.
       \end{cases}
\]
The following constants are finite and nonnegative. They depend
on the observation and the model. Formulas are in
Section~\ref{sec:constants}. In statements with \(C+o(1)\)
we allow \(C=0\).

\begin{thm}\label{th:moment}
For every fixed \(q>1\) in the Steinhaus model, and every fixed
\(1<q<q_0\) in the Rademacher model,
\begin{equation}\label{eq:reg}
             \EE T_X^{2q}
               =\big(C(q,F)+o(1)\big)L^{(q-1)^2}.
\end{equation}
For Rademacher, if \(q=q(X)\to q_0\), including \(q=q_0\),
\begin{equation}\label{eq:trans}
             \EE T_X^{2q}
               =\big(D(F)+o(1)\big)L^{(q-1)^2} b_q(L).
\end{equation}
For Rademacher and every fixed \(q>q_0\),
\begin{equation}\label{eq:high}
             \EE T_X^{2q}
               =\big(C_0(q,F)+o(1)\big)L^{q(2q-3)}.
\end{equation}
The errors in \eqref{eq:reg} and \eqref{eq:high} are uniform
on compact subsets of their stated open ranges. The coefficients
\(C,C_0\) are continuous there, and for signs,
\begin{equation}\label{eq:match}
  \lim_{q\uparrow q_0}(1-a)C(q,F)
       =D(F)=\lim_{q\downarrow q_0}(a-1)C_0(q,F).
\end{equation}
For each of the individual absolute and one-sided observations
listed after \eqref{eq:tests}, the relevant constants are
strictly positive.
\end{thm}

For signs we can therefore use a single formula
\[
  \EE T_X^{2q}=(\bM(q,F)+o(1))L^{(q-1)^2} b_q(L)
\]
uniformly on compact subsets of \(q>1\), where the continuous
coefficient \(\bM\) is \((1-a)C\) below \(q_0\), \(D\) at
\(q_0\) and \((a-1)C_0\) above it. For example, if \(q=q_0+t/\ell\) for fixed real \(t\), the
ratio \(b_q(L)/\ell\) tends to
\((e^{\sqrt5 t}-1)/(\sqrt5 t)\), interpreted as one at zero.
It matters here that the exponent \((q-1)^2\) in
\eqref{eq:trans} is evaluated at the moving \(q\).

For Rademacher set
\[
             M_\pm(X)=\sup_{1\le x\le X}(\pm S(x))_+ .
\]
For \(1<q\le q_0\) fixed, the formulas for the constants give
\begin{equation}\label{eq:both}
    \EE |M_+(X)-M_-(X)|^{2q}
              =o\big(\EE M_+(X)^{2q}\big).
\end{equation}
In this range a large contribution to a moment of the maximum
comes with a contribution of nearly the same size on the opposite
side. The explanation is a rapidly oscillating phase multiplying
a slowly varying complex amplitude. At the terminal point, the
two signs have equal leading constants in \eqref{eq:reg}
and~\eqref{eq:trans}. In the range of \eqref{eq:high} they need
not agree. For instance at every odd integer \(r\ge5\) their
difference is positive by \cite[Theorem 4]{HNR}.

\subsection{Precise deviations}

The following three formulas describe the different probability
scales. Let \(\GN\) denote the standard normal distribution
function. Fix \(A>0\).

\begin{thm}\label{th:ld}
In the range of \eqref{eq:reg}, for \(|b|\le A\sqrt\ell\),
\begin{equation}\label{eq:ldreg}
 \PP(T_X>e^b L^{q-1}) =
    \frac{C(q,F)+o(1)}{r\sqrt{\pi\ell}}\,
         e^{-rb-b^2/\ell} L^{1-q^2}.
\end{equation}
In the range of \eqref{eq:high}, for \(|b|\le A\sqrt\ell\),
\begin{equation}\label{eq:ldhigh}
 \PP(T_X> e^b L^{r-3/2}) =
   \frac{C_0(q,F)+o(1)}{r\sqrt{2\pi\ell}}\,
           e^{-rb-b^2/(2\ell)} L^{-r^2/2}.
\end{equation}
The errors are uniform in the indicated windows and on compact
subsets of the corresponding open ranges of \(q\).
\end{thm}

For Rademacher there is a gap between the two ranges of levels.
Put \(r_0=2q_0\), \(c_-=q_0-1\) and \(c_+=r_0-3/2\),
so that \(c_+-c_-=\kappa\). The gap extends from the power
\(c_-=0.618\ldots\) to \(c_+=1.736\ldots\).
For \(c>0\) set
\begin{equation}\label{eq:qstar}
 q_*=
 \begin{cases}
  1+c,&c<c_-,\\
  q_0,&c_-\le c\le c_+,\\
  (c+3/2)/2,&c>c_+,
 \end{cases}
 \quad
 H(c,F)=\frac{r_0}{2q_*}
 \begin{cases}
   2\kappa(c_--c) C(q_*,F),&c<c_-,\\
   D(F),&c_-\le c\le c_+,\\
   \kappa(c-c_+) C_0(q_*,F),&c>c_+ .
 \end{cases}
\end{equation}
The factor \(H\) is continuous by \eqref{eq:match} and is
constant on the gap.

\begin{thm}\label{th:gap}
For Rademacher, uniformly for \(c\) in each compact subset of
\((0,\infty)\),
\begin{equation}\label{eq:gap}
 \PP(T_X>L^c) =
    \frac{H(c,F)+o(1)}{r_0\kappa} L^{(q_0-1)^2-r_0c}
  \left[\GN\big((c-c_-)\sqrt{2\ell}\big)
       -\GN\big((c-c_+)\sqrt{\ell}\big)\right].
\end{equation}
\end{thm}

For \(c_-<c<c_+\) fixed, the factor in brackets tends to one.
At either endpoint it tends to one half. Integrating the interior
power law in \(m=L^c\) against \(r_0m^{r_0-1}\,dm\) over
this range recovers the extra factor \(\ell\) in
\eqref{eq:trans}. Outside the interval the normal tails in
\eqref{eq:gap} reproduce the powers in Theorem~\ref{th:ld}.
Uniformity in the coefficient includes approaches to either end
at arbitrary rates. For instance \(c=c_--\ell^{-1/4}\) lies
beyond a bounded normal window and approaches the endpoint
of the range of \eqref{eq:ldreg}.

\subsection{What does one see before a large value?}

Fix \(c>0\), \(b\in\R\), and condition on the event
\begin{equation}\label{eq:event}
           |S(X)|>m_X,\qquad m_X=L^c e^{b\sqrt\ell}.
\end{equation}
For Steinhaus put \(q=1+c\). For Rademacher put \(q=q_*(c)\)
as in \eqref{eq:qstar}. On a fixed interval \([-B,0]\),
\(B>0\), observe the path
\[
                 J_X(v)=S(Xe^v)/S(X).
\]
In the following theorem the frequency densities are
normalized to have integral one.

\begin{thm}\label{th:localpath}
Under \eqref{eq:event} the path \(J_X\) converges in law
in the uniform norm as follows.
\begin{enumerate}[label=(\roman*)]
\item For Steinhaus the limit is \(e^{itv}\), with \(t\in\R\)
of density proportional to \(|w(t)|^{2q}\), where
\(w(t)=1/(2\pi(1/2+it))\).
\item For Rademacher with \(c<c_-\) the limit is
\(\cos(\theta+tv)/\cos\theta\). Here \(t>0\) has density
proportional to
\(|w(t)|^{2q}\beta_{\rd}(q,t)|\zeta(1+2it)|^a\),
with \(\beta_{\rd}\) as in \eqref{eq:betaR}.
Independently, \(\theta\) has density proportional to
\(|\cos\theta|^{2q}\) on \([0,2\pi]\).
\item For Rademacher with \(c\ge c_-\) the limit is constant
one.
\end{enumerate}
Jointly, \(|S(X)|/m_X\) has an independent limit of tail
probability \(\lambda^{-2q}\), \(\lambda\ge1\).
\end{thm}

For Rademacher write
\[
     D_X=\inf\{1-u:0\le u\le1,\ S(X^u)S(X)\le0\},
\]
using one if the set is empty. This measures the distance in
powers of \(X\) to the last zero or observation of the opposite
sign. On \eqref{eq:event} it is positive for large \(X\),
since even at an integer \(X\) the last summand changes
\(S(X)\) by at most \(1/\sqrt X\) relative to its left limit.

\begin{thm}\label{th:last}
In the Rademacher model under \eqref{eq:event}, if \(c<c_-\),
then \(LD_X\) converges in law to
\(\inf\{z>0:\cos(\theta-z)=0\}/t\) with the variables in
Theorem~\ref{th:localpath}(ii). If \(c>c_+\), then
\(\log(1/D_X)\) is bounded in probability.
If \(c_-\le c\le c_+\), put \(\rho_c=(c-c_-)/\kappa\).
Then
\begin{equation}\label{eq:last}
 \frac{\log(1/D_X)-(1-\rho_c)\ell+b\sqrt\ell/\kappa}{\sqrt\ell}
               \ \CLT\ \frac{\sqrt{(1+\rho_c)/2}}{\kappa}\,Z .
\end{equation}
In the interior \(Z\) is standard normal. At \(c_-\) use
a standard normal conditioned on \(Z\le\sqrt2 b\), and at
\(c_+\) one conditioned on \(Z\ge b\).
\end{thm}

For instance at the midpoint and \(b=0\), the logarithm
of \(1/D_X\) is centred at \(\ell/2\). The nondegenerate
fluctuations on the scale \(\sqrt\ell\) occur even though on
every fixed multiplicative interval ending at \(X\) the ratio
in Theorem~\ref{th:localpath} tends to one.

We give a more general statement that also recovers the
oscillation on a scale chosen from the path itself. Define
\[
  \alpha(\theta)=\inf\{z>0:\cos(\theta-z)=0\},\qquad
  K_X(z)=\frac{S(X^{(1-zD_X)_+})}{S(X)},\qquad z\ge0.
\]
Let \(c_X\to c_*>0\) and condition now on \(|S(X)|>L^{c_X}\).
If \(c_*\in[c_-,c_+]\), set
\begin{equation}\label{eq:cdf}
 z_d=\frac{(c_X-c_-)\ell-\kappa d}{\sqrt{(\ell+d)/2}},
 \qquad
 P_X(x)=\frac{\GN(z_{\ell-x})-\GN(z_\ell)}
                    {\GN(z_0)-\GN(z_\ell)}\quad (0\le x\le\ell).
\end{equation}
Extend \(P_X\) by zero and one on the left and right.
This is a distribution function.

\begin{thm}\label{th:clock}
For Rademacher, if \(0<c_*\le c_+\), the conditional limit
in law on every bounded interval \(0\le z\le B\), in the
uniform norm, is
\begin{equation}\label{eq:clock}
       K_X(z)\ \CLT\ \frac{\cos(\theta-\alpha(\theta)z)}{\cos\theta}
\end{equation}
where \(\theta\) has density proportional to
\(|\cos\theta|^{2q_*(c_*)}\). For \(c_*\in[c_-,c_+]\),
\begin{equation}\label{eq:lawclock}
   \sup_{x\in\R}\left|
      \PP\big(\log(1/D_X)\le x\mid |S(X)|>L^{c_X}\big)
                 -P_X(x)\right|\to0 .
\end{equation}
Jointly with \eqref{eq:clock},
\(P_X(\log(1/D_X))\) tends to an independent uniform random
variable on \([0,1]\). The limiting excess
\(|S(X)|/L^{c_X}\) is independent of the preceding limits,
with tail \(\lambda^{-2q_*(c_*)}\) for \(\lambda\ge1\).
\end{thm}

Thus the first zero of the limiting path in \eqref{eq:clock}
is at one. For example, when \(c_*\) is in the interior of
the gap, a fixed multiplicative window at the endpoint sees
a constant, while the random window reveals a cosine.
Equation~\eqref{eq:lawclock} gives \eqref{eq:last} on taking
\(c_X=c+b/\sqrt\ell\). It also gives two exponential limits
for approaches from outside. With \(E\) of exponential law
of mean one, if \(\delta_X\to0\) and
\(\delta_X\sqrt\ell\to+\infty\), we have
\begin{align}
 2\kappa\delta_X\log(LD_X)&\ \CLT\ E
            &&\text{for } c_X=c_- -\delta_X,\label{eq:leftExp}\\
 \kappa\delta_X\log(1/D_X)&\ \CLT\ E
            &&\text{for } c_X=c_+ +\delta_X.\label{eq:rightExp}
\end{align}

\subsection{Comparison with earlier work}

The Steinhaus asymptotic for each fixed positive integer \(q\)
and the absolute terminal value was proved independently by Harper,
Nikeghbali and Radziwi\l\l\ \cite[Theorem 3]{HNR} and Heap and
Lindqvist \cite[Theorem 1]{HL}. The authors of
\cite[p.~5]{HNR} also credit Granville and Soundararajan
with an independent unpublished proof. For Rademacher the corresponding
results are \cite[Theorem 4]{HNR} for ordinary moments and
\cite[Theorem 4]{HL} for even moments. The arithmetic factors
in these works reappear below. Section~\ref{sec:integers} makes
the normalization explicit for small integer orders.

For Steinhaus, the second line of Conjecture 1 in \cite{HNR}
asks for an asymptotic with a positive constant for every fixed
real \(q\ge1\). Equation~\eqref{eq:reg} gives this for \(q>1\).
At \(q=1\) it follows by orthogonality. The first line, for
\(0<q<1\), was disproved by Harper's low moment estimates
\cite[Theorem 1]{Har}. For \(q\ge1\), Harper
\cite[Theorems 1 and 2]{Har2} determined the orders of magnitude
in both models, including the transition at \(q_0\) and its
logarithmic factor. Those bounds allow \(q\) to grow with \(X\).
The question of an equivalent for fixed nonintegral \(q\) is
noted after Theorem 1 of that paper. Here the leading coefficient
is given by a limit of moments of complex Gaussian integrals
in the range of \eqref{eq:reg} and by an integral driven by
a real noise in the range of \eqref{eq:high}.

The support condition for signs matters even at order three.
If we extend the same prime signs completely multiplicatively,
the normalized sum has third absolute moment of order \(L^3\)
by \cite[Theorem 1.4]{PoulyTilt}, compared with \(L^{1/4}\)
here. Yet at their typical scale \(\ell^{-1/4}\) the two sums
have a joint limit after rescaling \cite[Theorem 1.2]{PoulyCritical}.

Harper \cite[Corollary 1]{Har2} gives for the absolute terminal
value and \(2\le m\le\sqrt L\) the upper bound
\(m^{-2}\exp(-(\log m)^2/\ell)\), up to a constant.
See also \cite[Corollary 2 and the discussion following it]{Har}
for lower bounds with the sum normalized by
\(\sqrt X/\ell^{1/4}\). For \(m=L^c\), \(0<c\le1/2\) fixed,
\eqref{eq:ldreg} gives that expression times a positive constant
divided by \(\sqrt\ell\). For estimates in other ranges or
with different coefficients, see Hafouta
\cite[Theorems 2.6 and 2.8]{Haf} for upper bounds under the
Riemann hypothesis, including levels of order \(X\) for the
unnormalized real sum, and Aymone, Heap and Zhao
\cite[Theorems 1 and 2]{AHZ} for the Steinhaus sum with weights
\(1/\sqrt n\).

The almost sure study of maxima concerns another scale, as in
Durkan and Pearce-Crump \cite[Theorem 1]{DPC} and Verreault
\cite[Theorem 1.1]{Ver}. The maxima here enter through their
moments and their probabilities at a deterministic upper
cutoff \(X\). Similarly, for the sign sum Aymone
\cite[Theorem 1.1]{Ay2} proves infinitely many sign changes
almost surely. His local estimate \cite[Theorem 1.1]{Ay3}
bounds from below the probability of a change in a prescribed
interval. Theorems~\ref{th:last} and~\ref{th:clock} ask how far
one must look back from an endpoint conditioned to be large.

In the discussion of Perron inversion on pp.~7--8 of
\cite{Har2}, Harper points out the localization of the large
contributions to a short random interval of frequencies and the
difficulty of seeing this after taking absolute values. We use
the oscillation inside each interval. As in the discussion on
pp.~5--6 of \cite{Har2}, the small and large primes play
different roles. The estimate we need
compares the moment of a sum of such integrals with the sum of
their moments. It will apply even to a nonlinear function of the
path such as the difference in \eqref{eq:both}.

%% file: constants.tex
\section{The constants and the source of the transition}\label{sec:constants}

\subsection{The contribution away from frequency zero}

Let \(B\) be complex Brownian motion, with independent real
and imaginary parts of variance \(t/2\) at time \(t\), and put
\[
  w(t)=\frac{1}{2\pi(1/2+it)},\qquad
  G_q(v)=\exp\left(
      \int_0^1(e^{-ivt}-1)\frac{dB(t)}{\sqrt t}
        +q\int_0^1(e^{-ivt}-1)\frac{dt}t\right).
\]
We use the continuous version in \(v\), given for example by
the power series of the exponent. The expected sum of the
absolute values of its terms is bounded on every compact set.
For \(H\ge1\) define
\[
         Z_{q,H}(u)=\int_0^H e^{iuv}G_q(v)\,dv ,
            \qquad 0\le u\le1,\qquad M_{q,H}=\|Z_{q,H}\|_\infty.
\]
There is a finite measure \(\nu_q\) on \([0,1]\) such that,
for every continuous \(h\) on that interval,
\begin{equation}\label{eq:nu}
 \int h\,d\nu_q=\lim_{H\to\infty}\frac1H
        \EE\left[M_{q,H}^{2q}
          h\left(\frac{|Z_{q,H}(1)|}{M_{q,H}}\right)\right].
\end{equation}
Use zero for the integrand if \(M_{q,H}=0\).
The measure gives positive mass to \((0,1]\). For Lipschitz \(h\)
the error in \eqref{eq:nu} is \(O_{q,h}(H^{-\delta})\) for
some \(\delta=\delta(q)>0\). We prove these assertions in
Section~\ref{sec:regular}.

For a uniform angle \(\theta\) modulo \(2\pi\) define
\begin{align}
 U_{\st}(q,F)&=\int \EE_\theta F(ve^{i\theta},1)^{2q}\,d\nu_q(v),
                                                     \label{eq:US}\\
 U_{\rd}(q,F)&=\int \EE_\theta F(2v\cos\theta,2,2)^{2q}\,d\nu_q(v).
                                                     \label{eq:UR}
\end{align}
The subscripts refer to Steinhaus and Rademacher. The factors
of two in \eqref{eq:UR} result from pairing each frequency with
its negative. For example, in the Rademacher model taking the
difference of the two maxima in absolute value makes the
integrand vanish, giving \eqref{eq:both}.

Write \(\gn\) for Euler's constant. With \(\xi\) uniform on the
unit circle and \(\epsilon\) a fair sign, put
\begin{align}
 \beta_{\st}(q)&=e^{\gn q^2}
    \prod_p (1-p^{-1})^{q^2}\EE|1-\xi/\sqrt p|^{-2q},\label{eq:betaS}\\
 \beta_{\rd}(q,t)&=e^{\gn q^2}
     \prod_p (1-p^{-1})^{q^2}|1-p^{-1-2it}|^{a}
                       \EE|1+\epsilon p^{-1/2-it}|^{2q}.\label{eq:betaR}
\end{align}
The factors are \(1+O_q(p^{-2})\) uniformly in \(t\).
The constants in \eqref{eq:reg} are
\begin{equation}\label{eq:C}
 C(q,F)=
 \begin{cases}
  U_{\st}(q,F)\,\beta_{\st}(q)
            \displaystyle\int_\R |w(t)|^r\,dt,&\text{Steinhaus},\\[4pt]
  U_{\rd}(q,F)\displaystyle\int_0^\infty
      |w(t)|^r\beta_{\rd}(q,t)|\zeta(1+2it)|^a\,dt,&\text{Rademacher}.
 \end{cases}
\end{equation}
In the second line \(a<1\) makes the integral finite at zero.
At infinity use \(\zeta(1+2it)\ll\log(4+|t|)\) for \(|t|\ge1\).
The coefficient at the transition is
\begin{equation}\label{eq:D}
       D(F)=\tfrac12 U_{\rd}(q_0,F)\beta_{\rd}(q_0,0)|w(0)|^{r_0}.
\end{equation}

\subsection{The contribution at zero}

For \(q>q_0\) let \(W\) be standard real Brownian motion. Define
for complex \(z\)
\begin{align}
 G_r^0(z)&=\exp\left(
  \int_0^1(e^{-zt}-1)\frac{dW(t)}{\sqrt t}
 +\int_0^1\left[r(e^{-zt}-1)-\tfrac12(e^{-2zt}-1)\right]\frac{dt}t
                    \right),\label{eq:G0}\\
 Y^0(u)&=w(0)\lim_{n\to\infty}
      \int_{-2^n}^{2^n}e^{iuv}G_r^0(iv)\,dv.\label{eq:Y0}
\end{align}
The limit exists locally uniformly in \(u\in\R\), almost surely
and in \(r\)-th mean, and is real and zero for \(u\le0\).
Its value at 1 has a law equivalent to Lebesgue measure. Put
\begin{equation}\label{eq:C0}
 C_0(q,F)=\alpha(r)\EE\Psi(Y^0)^r,\quad
 \alpha(r)=e^{\gn r(r-1)/2}
       \prod_p (1-p^{-1})^{r(r-1)/2}\EE(1+\epsilon/\sqrt p)^r .
\end{equation}
These formulas give the positivity statements in
Theorem~\ref{th:moment}, once the claims about \(\nu_q\) and
\(Y^0\) have been proved.

\subsection{Why two laws occur}

Write \(P(\tau)\) for the Euler product of \(f\) up to \(X\) at
\(1/2+i\tau/L\). After smoothing the cutoff, the path \(Y_X=L S_X\)
is an integral of \(e^{iu\tau}P(\tau)w(\tau/L)\) with a smooth
factor cutting off very large frequencies. First suppose
\(|\tau|\le L\). A unit interval costs at most a constant times
\(\EE|P(\tau)|^{2q}\). In the complex model this is of order
\(L^{q^2}\), independent of \(\tau\). For signs the order is
\[
           L^{q^2}\left(\frac{L}{1+|\tau|}\right)^a .
\]
If one can add the contributions of intervals longer than the
correlation length, one is led to the sum of \((1+j)^{-a}\)
over \(0\le j\le L\). This explains the two powers and the
transition in Theorem~\ref{th:moment}. To evaluate the constants
one has to retain the dependence at bounded frequency distances.
Changing probability by \(|P(\tau)|^{2q}\) and dividing by
\(P(\tau)\) gives the law \(G_q\) away from zero, and \(G_r^0\)
when the change is made at zero in the sign model.

The calculation of probabilities uses one more feature.
For signs set \(d=\log(L/\tau)\) when \(1\le\tau\le L\).
Under the changed law the logarithm of \(|P(\tau)|\) has mean
\(q\ell+(q-1/2)d+O_q(1)\) and variance \((\ell+d)/2+O_q(1)\).
At \(q=q_0\), the moment gives asymptotically equal weight per
unit of \(d\) away from the endpoints. Integrating a local
normal probability with this moving mean produces the two
distribution functions of \eqref{eq:gap}.

Section~\ref{sec:products} gives the estimates on the products.
Sections~\ref{sec:weighted} and~\ref{sec:add} prove additivity
on frequency intervals. The passage to the exact sums and the
control of the omitted frequencies are in Section~\ref{sec:fourier}.
Sections~\ref{sec:regular} and~\ref{sec:origin} prove the moment
formulas. Sections~\ref{sec:local} and~\ref{sec:prob} carry out
the local change of probability and the summation over \(d\).
Section~\ref{sec:shape} treats the paths under
\eqref{eq:event}, including their graphs on the scale of powers
of \(X\). The last section checks the constants by integer counts.

%% file: products.tex
\section{Products at one frequency and near it}\label{sec:products}

In estimates involving \(q\) we may take it in a compact subset of
\((1,\infty)\) unless a smaller range is specified. Constants in
bounds and positive exponents denoted by \(\delta\) may change
from line to line. Write \(\iota=0\) for Steinhaus and \(\iota=1\)
for Rademacher. Put
\[
 t_p=\frac{\log p}L,\qquad
 A_p(v)=
 \begin{cases}
  (1-f(p)p^{-1/2}e^{-ivt_p})^{-1},&\iota=0,\\
  1+f(p)p^{-1/2}e^{-ivt_p},&\iota=1 .
 \end{cases}
\]
For a set \(E\) of primes up to \(X\) put \(P_E(v)=\prod_{p\in E}A_p(v)\).
Omit \(E\) for the full set and use subscripts \(\le y,>y\) for
restrictions within that set. For real \(\tau\) write
\begin{equation}\label{eq:tilt}
     \frac{d\Qt_\tau}{d\PP}=
         \frac{|P(\tau)|^r}{\EE|P(\tau)|^r},\qquad
 R_{E,\tau}(v)=\frac{P_E(\tau+v)}{P_E(\tau)} .
\end{equation}
Use \(\Et_\tau\) for expectation under \(\Qt_\tau\).
The prime variables stay independent. On any subset their law
uses just the factors of that subset in \eqref{eq:tilt}.

\subsection{Prime sums}

Throughout, if the absolute frequencies are at most \(T\), we
use \(\Lambda=\log(4+T/L)\). For \(1\le V\le L\), let
\(y=\exp(L/V)\). For \(|b|\le 4T\) and \(y\le z\le X\),
\begin{equation}\label{eq:primes}
 \sum_{y<p\le z}\frac{\cos(bt_p)}p
       \le \log^+\frac V{1+|b|}+O(1+\log\Lambda).
\end{equation}
Here \(\log^+x=\max(0,\log x)\). The same bound with \(V=L\)
holds when the sum starts at 2 inclusive. To see this, write
\(t=|b|/L\). The part where \(\log p\le C\log^2(4+t)\)
costs \(O(1+\log\Lambda)\) by Mertens' theorem. On the rest,
partial summation with the classical prime number theorem
\[
        \pi(x)=\operatorname{Li}(x)+O(xe^{-c\sqrt{\log x}})
\]
gives the integral of \(\cos(tv)\,dv/v\) over the corresponding
interval in \(\log p\), with error
\(O(1+(1+t)\int_{C\log^2(4+t)}^\infty e^{-c\sqrt v}\,dv)=O(1)\)
for \(C\) sufficiently large. Integrate trivially up to \(1/t\)
and by parts thereafter. The case \(t=0\) is immediate.
In the same way, uniformly for \(|b|\le L\ell^B\), with any
fixed \(B>0\),
\begin{align}
  \sum_{p\le X}\frac{\cos(bt_p)}p
       &=\log^+\frac L{1+|b|}+O_B(1+\log\log(4+|b|/L)),\label{eq:prme}\\
  \sum_{p\le X}\frac{\sin(bt_p)}p
       &=O_B(1+\log\log(4+|b|/L)).\label{eq:prsin}
\end{align}
Use \(\cos v=1+O(v^2)\), \(\sin v=O(v)\) at the lower end.
If \(\log p\ge\ell\) and \(|b|\le L\ell^B\), the sine sum on
any such subinterval is \(O_B(1)\).

The local expansion, uniformly for real \(\tau\), is
\begin{equation}\label{eq:localprod}
     \log\EE|A_p(\tau)|^r
       =\frac{q^2+\iota a\cos(2\tau t_p)}p+O_q(p^{-2}).
\end{equation}
Indeed, for signs expand the two powers of \(1+f(p)p^{-1/2}
e^{\pm i\tau t_p}\) and average, and for phases only matching
powers in the two series survive. Thus
\begin{align}
 \EE|P(\tau)|^r &\sim L^{q^2}\beta_{\st}(q) &&(\iota=0),\label{eq:PMs}\\
 \EE|P(0)|^r &\sim L^{q^2+a}\alpha(r) &&(\iota=1).\label{eq:PMr}
\end{align}
For signs, uniformly as \(\tau\to+\infty\), \(t=\tau/L\le\ell^B\),
\begin{equation}\label{eq:away}
   \EE|P(\tau)|^r=(1+o(1))L^{q^2}
                   |\zeta(1+2it)|^a\beta_{\rd}(q,t).
\end{equation}
In fact the logarithm of the modulus of the zeta product above
\(X\) is \(O(1/\tau)+o(1)\), by the same partial summation,
now starting at \(L\). The product on the line one at \(t>0\)
can be obtained first to the right of that line and then by
continuity, using the convergence of \(\sum_p p^{-1-2it}\).
This proves \eqref{eq:away} by Mertens' theorem and the absolutely
convergent correction in \eqref{eq:betaR}.

For later use the upper bound on the shorter product is
\begin{equation}\label{eq:shortP}
 \EE|P_{\le y}(\tau)|^r
   \ll \Lambda^C (L/V)^{q^2}
          \left(1+\frac L{V+|\tau|}\right)^{\iota a},
                 \qquad |\tau|\le T .
\end{equation}
Apply \eqref{eq:primes} with \(\log y\) in place of \(L\),
adjusting the scaled frequency accordingly.
The same reasoning gives a bound \(O_m(V^{C_m})\)
for any fixed positive or negative moment of the modulus of
any subproduct on \(p>y\), directly from the expansion with a
bounded coefficient of \(1/p\).

\subsection{Changing the frequency under the new law}

\begin{lem}\label{lem:ratio}
For \(m\ge1\) fixed, \(E\subset\{p\le X\}\), and real \(\tau\),
\begin{align}
 \Et_\tau\sup_{|v|\le V,\ v\in\R}|R_{E,\tau}(v)|^m
      &\ll_m (2+V)^{C_m}, &&1\le V\le L,\label{eq:ratioall}\\
 \Et_\tau\sup_{|v|\le V,\ v\in\R}|R_{E,\tau}(v)-1|^m
      &\ll_m (V/K)^m, &&1\le V\le K\le L,\quad
                       E\subset\{p\le e^{L/K}\}.\label{eq:ratiosmall}
\end{align}
In particular the supremum of the product on the left of
\eqref{eq:shortP} over a real interval of radius \(V\) about
\(\tau\) satisfies that same bound.
\end{lem}
\begin{proof}
Use analytic logarithms given by their power series. For a
single prime the logarithm of the ratio is
\[
  p^{-1/2} f(p)e^{-i\tau t_p}(e^{-ivt_p}-1)
                     +O(p^{-1}\min(1,|v|t_p))
\]
whenever \(|\Im v|t_p\le1/8\). The error bound follows by summing
the series from degree two, using the derivative when
\(|v|t_p\le1\). Under \(\Qt_\tau\) one has
\(\Et_\tau f(p)=O(p^{-1/2})\). By expanding the exponential of
\(m\) times the real part, the expectation of the modulus of
the local ratio to the power \(m\) is at most
\(1+C_m\min(1,|v|t_p)/p\). We have
\[
  \sum_{p\le X}\frac{\min(1,|v|t_p)}p\ll \log(2+|v|)
\]
by splitting at \(t_p=1/|v|\) and using Mertens' estimates.
The submean inequality in discs of radius \(1/8\) about real
points, followed by integration on the enclosing strip, gives
\eqref{eq:ratioall}. For primes up to \(e^{L/K}\), the sum is
\(O(1)\) on \(|\Re v|\le2K,\ |\Im v|\le K/8\).
Rescaling the discs gives a bounded \(m\)-th moment of the
supremum in a complex neighbourhood of \([-K,K]\) of radius
\(K/32\). Cauchy's estimate for the derivative and the value
one at zero prove \eqref{eq:ratiosmall}. The last assertion uses
\eqref{eq:tilt} at the central frequency.
\end{proof}

\begin{prop}\label{prop:ratio}
Fix a bounded real interval of \(v\)'s. Under \(\Qt_\tau\) the
following convergences in law hold in the uniform norm, also
with convergence of expectations for continuous tests of
polynomial growth.
\begin{enumerate}[label=(\roman*)]
\item In the Steinhaus model, at any real \(\tau=\tau(X)\),
\(R_\tau(v)\CLT G_q(v)\).
The same holds for signs if \(\tau\to+\infty\) with
\(\tau/L\) bounded.
In these cases the joint limit with \(P(\tau)/|P(\tau)|\)
has an independent uniform phase.
\item In the Rademacher model at \(\tau=0\),
\(R_0(v)\CLT G_r^0(iv)\), with the definition in
\eqref{eq:G0} for every \(r=2q>2\).
\end{enumerate}
These statements also hold for \(q\) tending to a fixed value
greater than one, with that value in the limits.
\end{prop}
\begin{proof}
Put \(b_p=f(p)e^{-i\tau t_p}\) and \(h_v(t)=e^{-ivt}-1\).
The tilted means and second moments satisfy
\begin{align*}
 \Et_\tau b_p&=q p^{-1/2}(1+\iota e^{-2i\tau t_p})+O(p^{-1}),\\
 \Et_\tau|b_p|^2&=1,\qquad
 \Et_\tau b_p^2=\iota e^{-2i\tau t_p}+O(p^{-1/2}).
\end{align*}
This follows by expanding the local density in \eqref{eq:tilt}.
The logarithm of the ratio is
\[
  \sum_{p\le X}\frac{b_p}{\sqrt p}h_v(t_p)
 +\frac{1-2\iota}{2}\sum_{p\le X}\frac{b_p^2}p h_{2v}(t_p)+o(1).
\]
The remaining terms are dominated on the interval by
\(C\sum_p t_p/p^{3/2}=O(1/L)\). The centred part of the second
sum tends to zero in mean square at each \(v\), since
\(\sum_p t_p^2/p^2\ll L^{-2}\).

For a continuously differentiable \(h\) on \([0,1]\) with
\(h(0)=0\), partial summation gives
\[
 \sum_{p\le X}h(t_p)/p\longrightarrow\int_0^1 h(t)\,\frac{dt}t,
 \qquad
 \sum_{p\le X} e^{-2i\tau t_p}h(t_p)/p\longrightarrow 0
\]
in the second assertion when \(\tau\to+\infty,\ \tau=O(L)\).
Indeed the range \(t_p<\eta\) costs \(O_h(\eta)\). On the
remaining range use the prime number theorem as above and then
the Riemann--Lebesgue lemma. Thus the drift of the logarithm
has the asserted limit in each case. The centred first sum has
limiting complex covariance
\(\int_0^1 h_v(t)\ol{h_{v'}(t)}\,dt/t\). The covariance without
conjugation tends to zero in (i) and to
\(\int_0^1 h_v(t)h_{v'}(t)\,dt/t\) in (ii). The largest centred
summand tends to zero, so the real multivariate central limit
theorem applies to the real and imaginary parts. For tightness,
the derivatives on the interval have bounded second moments
uniformly in \(v\), by the same expansions with the extra
factor \(t_p\). Integrate their squares and use Cauchy--Schwarz
on increments. Exponentiation and Lemma~\ref{lem:ratio} give
the convergence of the ratios and moments.

For the phase in (i), first omit \(p\le X^\eta\) in the ratio.
The cost tends to zero with \(\eta\) by Lemma~\ref{lem:ratio}
and independence, or by the expansions just used. At fixed
\(\eta>0\), each nonzero integer Fourier coefficient of the
phase from those primes tends to zero. Indeed for an integer
\(k\ne0\) the local coefficient has modulus at most
\[
  \exp\left(-\frac{k^2}{2p}
           \Var_{\Qt_\tau}(\Im b_p)+O_k(p^{-3/2})\right).
\]
For phases the variance is \(1/2+O(p^{-1/2})\), and for signs
it is \(\sin^2(\tau t_p)+O(p^{-1/2})\). In the latter case the
sum of \(\sin^2(\tau t_p)/p\) up to \(X^\eta\) tends to infinity
by \eqref{eq:primes}, applied with the corresponding shorter
cutoff. The early phase is independent of all remaining primes,
so this proves the independence and uniformity claimed.
\end{proof}

%% file: weighted.tex
\section{Two separated intervals and two maxima}\label{sec:weighted}

Here the probability is the original one. Let \(1\le V\le L\),
\(y=\exp(L/V)\), and let \(I_1,I_2\subset[-T,T]\) have lengths
at most \(V\). In the sign model take both intervals in
\([0,\infty)\). For deterministic measurable weights \(|b_i|\le1/V\)
supported on \(I_i\), set
\begin{equation}\label{eq:J}
 J_i(u)=\int e^{iu\tau} b_i(\tau)P_{>y}(\tau)\,d\tau,\qquad
 J_i^*=\sup_{|u|\le D_0}|J_i(u)| ,
\end{equation}
where \(D_0\ge1\) is fixed. The estimates are uniform in the
weights, so they also hold conditionally for weights depending
on primes at most \(y\).

\begin{prop}\label{prop:cross}
Suppose \(\dist(I_1,I_2)\ge V^{1-\eta}\), \(0<\eta<1/2\).
Then with \(\Lambda=\log(4+T/L)\), for every \(\eps>0\),
\begin{equation}\label{eq:cross}
        \EE (J_1^*J_2^*)^2\ll_{\eps,D_0}
                       V^{4\eta+\eps}\Lambda^C .
\end{equation}
\end{prop}

At two prescribed times one can expand the product before
averaging. The factors from different intervals then cost
\(O(V^{4\eta}\Lambda^C)\) by \eqref{eq:primes}, and the two
remaining frequency differences cost at most logarithms on
integration. To keep this estimate for the maxima, we will
control the squared increments of both integrals by integrated
martingale maxima. A weighted inequality will then reduce the
problem to a calculation with just two frequencies.

\subsection{An inequality for two martingales}

Write \(\EE_k\) for conditional expectation in a finite filtration,
and \(H^*=\max_k\EE_k H\) for \(H\ge0\). For a complex martingale
\(B_k\) with terminal value \(B_N\),
\begin{equation}\label{eq:weighted}
       \EE H\max_k |B_k|^2\le 4\,\EE H^* |B_N|^2 .
\end{equation}
This is a weighted maximal inequality of Fefferman--Stein
type \cite{FS}. See \cite[Chapter 3]{HNVW} for martingale
maximal inequalities. We give a telescoping proof that keeps
track of the constant. Put \(f=|B_N|\),
\(M_k=\max_{j\le k}|B_j|\), with the preceding maximum at
the first step taken as zero, and \(H_k=\EE_k H\).
Write \(a=M_{k-1},\ b=M_k\). When \(b>a\) we have
\(b=|B_k|\le\EE_k f\). Hence
\[
  \EE H(b^2-a^2)\le 2\EE H_k(b-a)b
                      \le 2\EE H_k(b-a)(2f-b).
\]
In the last step use that \(H_k,b,a\) are measurable at
step \(k\). The deterministic inequality
\[
        2(b-a)(2f-b)\le (2f-a)_+^2-(2f-b)_+^2
\]
follows by expansion when \(b\le2f\), and by signs otherwise.
The right side is nonnegative, so after using this bound
we can replace \(H_k\) by \(H^*\) and telescope. This proves
\eqref{eq:weighted}.

Take two families \(B_{i,k}(v)\), \(i=1,2\), of martingales
for the same filtration, with positive integration measures
\(d\mu_i(v)\). They may be stopped at different deterministic
indices by keeping the values constant thereafter. Set
\[
           A_i=\int \max_k|B_{i,k}(v)|^2\,d\mu_i(v),\qquad
           D_i=\int |B_{i,N}(v)|^2\,d\mu_i(v).
\]
Assume all quantities in the following estimates are integrable,
as will hold for the finite products below. We have
\begin{equation}\label{eq:WD}
                \EE A_1 A_2\le16 \left(\EE D_1 D_2^*+\EE D_2 D_1^*\right) .
\end{equation}
Indeed, by the conditional \(L^2\) maximal inequality of Doob,
\(\EE_k A_i\le A_i+4\EE_k D_i\), separating the maximum up to
\(k\) and after \(k\). Apply \eqref{eq:weighted} with \(H=A_2\)
to the first family and integrate. The result is bounded by
\(4\EE D_1(A_2+4D_2^*)\). Apply \eqref{eq:weighted} once more,
with \(H=D_1\) on the second family. This proves \eqref{eq:WD}
without requiring independence between the martingales.

\subsection{One common bound for the increments at all times}

Work on a single interval, omitting the index \(i\), and write
\(I\subset[\tau_0,\tau_0+V]\). Reveal the primes \(p>y\) in
increasing order. Remove the factor \(e^{iu\tau_0}\) from
\(J(u)\), and let \(B_k(u)\) be the integral with the product
restricted to the first \(k\) of those primes. This is a
martingale for each \(u\) since the mean of each local factor
is one. If \(p\) is the next prime, the increment is
\begin{equation}\label{eq:inc}
   \sum_{m\ge1} f(p)^m p^{-m/2} e^{-im\tau_0t_p}
                         B_k(u-mt_p),
\end{equation}
where the sum uses only \(m=1\) for signs. Denote by \(c_p(u)\)
the predictable bound obtained by adding the moduli of the
summands. Cauchy--Schwarz gives
\[
 c_p(u)^2\ll \frac1p\sum_{m\ge1}2^{-(m-1)/2}|B_k(u-mt_p)|^2,
\]
by first using the weights \(p^{-(m-1)/2}\).

Divide the primes into blocks \(M\le\log p<2M\), with
\(M=2^j L/V\), \(j\ge0\), always retaining \(y<p\le X\).
Let \(N_M\) be the index of the last retained prime in a
nonempty block. For each of the two martingales \(B_k\) and
\(B'_k/V\), stopped at \(N_M\), form \(A,D\) as in
\eqref{eq:WD} with measure \((L/M)\,dv\) on \(\R\). Use
\(A_M\) for the sum of these two \(A\)'s. Then simultaneously
for all real \(u\),
\begin{equation}\label{eq:Q}
              \sum_{p>y,\ p\le X} c_p(u)^2
                        \ll \sum_M A_M .
\end{equation}
In fact, for fixed \(m\), an interval of length \(1/V\) in the
variable \(u-mt_p\) restricts \(\log p\) to an interval of
length at most \(L/V\). Subdivide into intervals of length
one and use \(\pi(z)\ll z/\log z\). This gives
\(\sum 1/p\ll L/(VM)\) per interval in the block. On any such
interval \(E\),
\[
             \sup_E |B_k|^2
             \ll V\int_E (|B_k|^2+|B'_k/V|^2)\,dv
\]
by integrating the derivative from a point of at most mean
square size. Partition \(\R\) into these intervals and take the
maximum over \(k\le N_M\) inside the integrals. Summing first
over the intervals, then over \(m\) and \(M\), proves \eqref{eq:Q}.
In particular the martingales on the right are now evaluated
at one fixed argument \(v\) at a time.

\subsection{Products of the bounds}

Each terminal integral \(D\) in the preceding construction is,
by Plancherel, an integral against \(2\pi (L/M)|b(\tau)|^2d\tau\)
of the product of \(|A_p(\tau)|^2\) up to the stopping index,
starting above \(y\). For the derivative there is a further
factor \((\tau-\tau_0)^2/V^2\le1\). As
\[
    \prod_{y<p\le\min(X,e^{2M})}\EE|A_p(\tau)|^2
         \ll M/\log y ,
\]
the mean of \(D\) is \(O(1)\). Equivalently, \(D\) is a positive
mixture of total weight \(O(1)\) of the terminal values of
\[
 W_k(\tau)=\prod_{p\ \mathrm{revealed\ by}\ k}
              \frac{|A_p(\tau)|^2}{\EE|A_p(\tau)|^2},
\]
stopped at the same index. These are nonnegative martingales,
so \(D^*\) is bounded by the same mixture of their maxima.

For \(s\in I_1,\ t\in I_2\), change the law by \(W_n(s)\), for
any fixed stopping index \(n\), and denote its expectation by
\(\EE'\). At any index \(k\) we have
\begin{align}
  \log\EE' W_k(t) &=
      2\sum_{p\ \mathrm{revealed\ by}\ \min(k,n)}
       \frac{\cos((t-s)t_p)+\iota\cos((t+s)t_p)}p+O(1)
                                                        \label{eq:wcos}\\
      &\le 4\eta\log V+O(1+\log\Lambda).\notag
\end{align}
The first equality follows from multiplying the two centred
linear terms \(2\Re(f(p)e^{-ist_p})/\sqrt p\) and
\(2\Re(f(p)e^{-itt_p})/\sqrt p\) in the normalized factors.
For the bound use \eqref{eq:primes}, noting that the sum of
the frequencies is also separated from zero when \(\iota=1\).

Under this new law, \(W_k(t)/\EE'W_k(t)\) is again a
nonnegative martingale by independence. For \(0<h\le2\) the
logarithm of its \((1+h)\)-moment at the terminal index is
\(O(h\log(2V))\). Indeed, each normalized local factor \(U\)
has mean one, is bounded above and away from zero, and satisfies
\(|U-1|\ll p^{-1/2}\). Taylor expansion at one gives
\(\EE' U^{1+h}\le1+Ch/p\). Apply Doob's inequality at
\(h=1/\log(2V)\) to the normalized martingale and use
\eqref{eq:wcos}. It follows that
\[
    \EE W_n(s)\max_k W_k(t)
                   \ll \log(2V)V^{4\eta}\Lambda^C .
\]
Integrating and using \eqref{eq:WD} gives
\begin{equation}\label{eq:AA}
  \EE A_{1,M_1}A_{2,M_2}
                   \ll \log(2V)V^{4\eta}\Lambda^C
\end{equation}
for any pair of blocks. Also \(\EE A_{i,M}\ll1\) by Doob's
ordinary \(L^2\) inequality.

\subsection{From increments to the maximum}

For completeness we justify the discretization in the martingale
argument. For fixed \(u\), put \(Q(u)=\sum_p c_p(u)^2\).
The exponential inequality for a centred real variable bounded
in absolute value by \(c\) gives the conditional bound
\(\EE_k e^{t\Re(B_{k+1}-B_k)}\le e^{t^2 c_p(u)^2/2}\).
Apply the associated exponential supermartingale at the terminal
index \(N\), with both signs and both components. For \(a,b>0\),
\[
 \PP\big(|B_N(u)-B_0(u)|>a,\ Q(u)\le b\big)
                       \le 4e^{-a^2/(4b)} .
\]
We claim for any fixed \(D>0\), outside an event of probability
\(O_D(V^{-D})\), that
\begin{equation}\label{eq:good}
                 (J^*)^2\ll_{D,D_0}
                   \log(2V)\left(1+\sum_M A_M\right).
\end{equation}
It suffices to take \(V\ge2\). The derivative of the demodulated
terminal integral is bounded by
\(V\int_I|b(\tau)P_{>y}(\tau)|\,d\tau\), which has second
moment bounded by a fixed power of \(V\). Choose a grid of mesh
\(V^{-B}\) on \([-D_0,D_0]\) with \(B\) large in terms of \(D\).
The interpolation error is at most one outside an event of
probability \(O_D(V^{-D})\). By the first moment bound on
\(A_M\), the sum in \eqref{eq:good} is at most \(V^{D+2}\)
with the same exception probability. Split one plus that sum
into dyadic intervals \([b,2b]\). On each interval \eqref{eq:Q}
gives \(Q(u)\ll b\) everywhere. Use the exponential inequality
at all grid points with \(a=C_{B,D}\sqrt{b\log(2V)}\) and sum
the probabilities. Since \(|B_0|\le1\), this proves
\eqref{eq:good}.

The eighth moments of \(J_i^*\) are at most a fixed power of
\(V\) by integrating absolute values and using the single product
estimate after \eqref{eq:shortP}. H\"older's inequality therefore
makes the contribution to \eqref{eq:cross} of the exceptional sets
bounded by one for \(D\) sufficiently large, up to a constant.
On the remaining set apply \eqref{eq:AA} to the two bounds
\eqref{eq:good}, with \(O(\log(2V))\) blocks on each side.
This proves Proposition~\ref{prop:cross}.

%% file: add.tex
\section{Adding the moments of intervals}\label{sec:add}

\subsection{Mixed estimates at higher orders}

Keep the notation and hypotheses of Proposition~\ref{prop:cross}.
For \(q>2\) in the sign model assume in addition
\(\inf I_i\ge cV\), \(i=1,2\), for a fixed \(c>0\).

\begin{lem}\label{lem:mixed}
For each \(q>1\) there exist \(\eta,\delta>0\) such that,
with this separation parameter \(\eta\),
\begin{equation}\label{eq:mixed}
                \EE (J_1^*J_2^*)^q
                  \ll V^{(q-1)^2-\delta}\Lambda^C .
\end{equation}
The parameters can be chosen uniformly for \(q\) in a compact
subset of \((1,\infty)\), with \(c,D_0\) fixed.
\end{lem}
\begin{proof}
For \(1<q\le2\) use \eqref{eq:cross} and H\"older's inequality.
At an even integer \(2k\ge4\), we claim
\begin{equation}\label{eq:mhigher}
      \EE(J_1^*J_2^*)^{2k}
      \ll V^{2(k-1)^2+2+C_k\eta+\eps}\Lambda^{C_k}.
\end{equation}
First fix \(u_1,u_2\). Expand the integrals, marking \(k\)
frequencies per interval with a plus sign and \(k\) with a minus
sign for conjugation. In the expectation of the product the
logarithm of the modulus of the local factor, for sufficiently
large \(p\), is bounded above by
\[
  \frac1p\sum_{j<l}^{\prime}
      \cos((\sigma_j\tau_j+\sigma_l\tau_l)t_p)
                   + O_k(p^{-3/2}).
\]
Here \(\sigma_j\) is the mark and the prime on the sum retains
only opposite marks for Steinhaus, all pairs for Rademacher.
Indeed, terms quadratic at a single position have zero mean
for Steinhaus and are absent for Rademacher. The bounded set
of remaining small primes costs a constant.

By \eqref{eq:primes}, all pairs between the intervals together
cost at most \(O_k(V^{C_k\eta}\Lambda^{C_k})\). Pairs of the
same mark in a single interval, if present, cost at most powers
of \(\Lambda\) by the distance from zero. In each interval the
\(k^2\) remaining pairs form the complete bipartite graph
with \(k\) vertices on each side. Each edge has a factor at most
\[
                 1+\frac{V}{1+|\tau_j-\tau_l|}
\]
up to a power of \(\Lambda\) and a constant. Keep a spanning
tree and bound the other \((k-1)^2\) factors by \(O(V)\).
Since each integration has measure bounded by \(d\tau_j/V\),
integrating from the leaves of the tree costs
\(O_k(\log^{2k-1}(2V))\) for the whole tree. This proves
\eqref{eq:mhigher} at fixed times with the \(+2\) in the exponent
omitted.

The same estimate holds if either integral, after removing its
left endpoint phase, is differentiated and divided by \(V\).
Indeed the new weight satisfies the same bound. For each
demodulated function \(B\) use
\[
   \sup_{|u|\le D_0}|B(u)|^{2k}\ll_k V
       \int_{-D_0-1}^{D_0+1} (|B|^{2k}+|B'/V|^{2k})\,du ,
\]
by integrating from a point of at most average size on an
interval of length \(1/V\). Apply this in both variables and
take expectations. This proves \eqref{eq:mhigher}.

Interpolate the exponents linearly by H\"older's inequality,
ignoring first the terms \(C_k\eta+\eps\). At 2 we use the
exponent 0 from Proposition~\ref{prop:cross}. The interpolating
line from 2 to 4 is \(2(q-2)\), below \((q-1)^2\) by
\((q-2)^2+1\). On subsequent intervals the chords of
\((q-2)^2/2+2\) lie at most \(1/2\) above that quadratic,
hence strictly below \((q-1)^2\). We can therefore take
\(\eps,\eta\) sufficiently small, uniformly on the stated compact
sets.
\end{proof}

\subsection{A bound and an approximation with the same scale}

For an interval \(I\) and a deterministic measurable weight
\(b\) with \(|b|\le1\) let
\begin{equation}\label{eq:Z}
             Z_I(u)=\int_I e^{iu\tau} b(\tau)P(\tau)\,d\tau .
\end{equation}
Use the norm on \([-D_0,D_0]\), or on \([0,1]\). We allow
real tests \(\bH\) of these functions such that
\begin{equation}\label{eq:H}
 \bH(0)=0,\qquad
 |\bH(z)-\bH(z')|\le K\|z-z'\|
                        (\|z\|+\|z'\|)^{r-1}.
\end{equation}
For instance \(\Psi(z)^r\) and \(\Psi(2\Re z)^r\) in the
respective models satisfy this condition. No homogeneity is
required. It follows by comparing with the larger term that
\begin{equation}\label{eq:twoH}
 |\bH(z+z')-\bH(z)-\bH(z')|
       \ll K\left(\|z\|^{r-1}\|z'\|+\|z'\|^{r-1}\|z\|\right).
\end{equation}

Call an interval \(I\subset[-T,T]\) of length \(V\),
\(1\le V\le L\), admissible if in the Rademacher case
\(\inf I\ge c V\) with \(c>0\) fixed. There is no further
restriction in the Steinhaus case. Put
\[
             B_I=
              \begin{cases}
                1,&\iota=0,\\
                (1+L/\inf I)^a,&\iota=1.
              \end{cases}
\]

\begin{prop}\label{prop:add}
For every admissible interval \(I\),
\begin{equation}\label{eq:single}
           \EE\|Z_I\|^r\ll V L^{q^2} B_I\Lambda^C .
\end{equation}
Let \(\mathcal P\) be a partition of \(I\) into intervals of
lengths between \(H\) and \(2H\), \(H\ge1\). For any test
as in \eqref{eq:H},
\begin{equation}\label{eq:add}
 \left|\EE\bH(Z_I)-\sum_{J\in\mathcal P}\EE\bH(Z_J)\right|
           \ll K H^{-\delta} V L^{q^2}B_I\Lambda^C .
\end{equation}
Here \(\delta>0\), and the estimates are locally uniform for
\(q>1\).
\end{prop}
\begin{proof}
Fix \(I\) and abbreviate \(B=L^{q^2}B_I\Lambda^{C_1}\)
with a large enough fixed \(C_1\). Consider any subinterval
\(J\) of length \(W\ge1\). If \(J_1,J_2\subset J\) have a gap
of length at least \(W^{1-\eta}\), then
\begin{equation}\label{eq:mfull}
       \EE(\|Z_{J_1}\|\|Z_{J_2}\|)^q
                          \ll WB\, W^{-\delta}.
\end{equation}
Indeed, use \eqref{eq:mixed} at \(V=W\) on the primes above
\(\exp(L/W)\), conditioning on the earlier primes. Include
their product in the weight after dividing it by its supremum
on \(J\). Restoring this supremum and the length factors costs
at most \(O(W^{2q}(L/W)^{q^2}B_I\Lambda^C)\) by
\eqref{eq:shortP} and Lemma~\ref{lem:ratio}. This proves
\eqref{eq:mfull} since \(2q+(q-1)^2-q^2=1\).

Let \(A\ge1\) be the least constant such that for every such
\(J\) and all weights
\[
                        \EE\|Z_J\|^r\le A W B .
\]
It is finite at fixed \(X,I\), by taking absolute values. For
lengths at most a fixed \(W_0\) the bound holds with
\(A=O_{W_0}(1)\) by \eqref{eq:shortP} with \(V=1\) and
Minkowski, absorbing the factor at the prime 2. In general
H\"older's inequality and \eqref{eq:mfull} give
\begin{equation}\label{eq:unbalanced}
 \EE \|Z_{J_1}\|^{r-1}\|Z_{J_2}\|
 \le
 (\EE\|Z_{J_1}\|^r)^{1-1/q}
  \left(\EE(\|Z_{J_1}\|\|Z_{J_2}\|)^q\right)^{1/q}
 \ll A W B\, W^{-\delta/q}
\end{equation}
for separated intervals of lengths at least one, in either
order.

Split \(J\) into two adjacent intervals whose lengths are each
at least \(W/8\), taking \(W\) sufficiently large in terms of
\(\eta\). Remove a middle interval of length \(W^{1-\eta}\),
centred on the cut. For the two remaining pieces
\eqref{eq:twoH} and \eqref{eq:unbalanced} prove additivity of
the expected test up to \(O(K A W B\, W^{-\delta/q})\).
Restoring the removed part in the parent and both children
costs \(O(K A W B\,W^{-\eta/r})\), by \eqref{eq:H}, H\"older's
inequality and the bound defining \(A\). Thus the error at
this split is \(O(K A W B\,W^{-\delta'})\) for some
\(\delta'>0\).

First take \(\bH(z)=\|z\|^r\) and repeatedly bisect any \(J\)
of length \(W>2W_0\) until the lengths are in \([W_0,2W_0]\).
The total error is \(O(AWB\,W_0^{-\delta'})\), with a constant
independent of \(W_0\), by geometric summation. The leaves
cost \(O_{W_0}(WB)\). Choose \(W_0\) so the coefficient of
\(A W B\) in the error is less than \(1/2\), and take the
supremum defining \(A\). This proves \(A\ll1\) and hence
\eqref{eq:single}.

For the partition in the statement split the ordered list of
intervals at its middle index, recursively. Each child has length
at least one eighth of its parent's length. Thus at each point
of \(I\) the sum of the negative powers of the successive lengths
containing it is \(O(H^{-\delta'})\). Integrate this bound to
sum the errors. For bounded \(H\) use
\eqref{eq:single} directly. This proves \eqref{eq:add}.
\end{proof}

%% file: fourier.tex
\section{Sharp cutoffs and the ends of the frequency range}\label{sec:fourier}

\subsection{The cost of smoothing all partial sums}

Fix a nonnegative smooth \(\rho\) of integral one supported in
\((0,1)\). With the convention that the sum is zero for \(x<1\),
put
\[
  Y_X=L S_X,\qquad
  Y_X^h(u)=\int_0^1 Y_X(u-hv/L)\rho(v)\,dv,\qquad h=L^{-D}.
\]
We take \(D\) sufficiently large depending on the compact set
of orders under consideration. For a random path \(Z\), write
\(\|Z\|_{[r]}=(\EE\|Z\|^r)^{1/r}\), with \(\|\cdot\|\)
the supremum norm. The powers used below are \(r>2\).

\begin{lem}\label{lem:smooth}
In either model, \(\|Y_X-Y_X^h\|_{[r]}\ll_r L\).
\end{lem}
\begin{proof}
Choose an even integer \(2m\ge\max(r,6)\). We first bound a
sum with real coefficients \(a_n\). For Steinhaus, orthogonality
after taking the \(m\)-th power and Cauchy--Schwarz over the
ordered factorizations of a given product give
\[
       \Big\|\sum a_n f(n)\Big\|_{2m}^2
             \le\sum \tau_m(n)|a_n|^2 .
\]
Here \(\tau_k\) counts ordered factorizations into \(k\)
positive integers. We used \(\tau_m(ab)\le\tau_m(a)\tau_m(b)\),
which follows on each prime power by splitting a list of
multiplicities. For Rademacher the right side with \(2m-1\)
in place of \(m\) suffices. Indeed for real \(a,b\),
\[
  \tfrac12\big((a+b)^{2m}+(a-b)^{2m}\big)
                        \le (a^2+(2m-1)b^2)^m
\]
by the binomial coefficients. Average over the last prime, use
Minkowski at order \(m\) and induct. Each prime dividing a
squarefree \(n\) thus costs the factor \(2m-1\).

In a dyadic block \(M\le n<2M\), \(M\le X\), take coefficients
of modulus at most \(M^{-1/2}\). On any subinterval with at most
\(bM\) integers the squared norm is \(O_m(b^{1/2} L^{C_m})\),
by Cauchy--Schwarz and
\[
      \tau_k(n)^2\le\tau_{k^2}(n),\qquad
      \sum_{n\le x}\tau_k(n)\le x(1+\log x)^{k-1}.
\]
The first inequality follows by realizing two multiplicity lists
of the same total as the row and column sums of a nonnegative
integral matrix on each prime. The second follows by summing
the first \(k-1\) factors. For a fixed sequence of coefficients
the maximum over such subintervals has \(2m\)-norm
\(O_m(b^{1/4-1/(2m)} L^{C_m})\). Indeed, at dyadic length
\(2^{-j}M\) take the maximum over the \(2^j\) aligned intervals
by summing their \(2m\)-moments. An arbitrary interval is a
union of at most two aligned intervals per scale, using only
lengths at most \(bM\), and the sum over scales is geometric.

For \(x\le X\) and \(xh\ge1\), the interval \((xe^{-h},x]\)
meets at most two dyadic blocks and contains \(O(hM)\) integers
in each. Apply the maximal estimate with constant coefficients
\(M^{-1/2}\), restoring the factor \(\sqrt{M/x}\) afterwards.
The change of the normalization \(x^{-1/2}\) contributes at
most \(O(h)\) times the maximum absolute normalized sum, whose
\(2m\)-norm is at most a power of \(L\) by the full block
estimate and summation over \(O(L)\) blocks. Take \(D\) large
to absorb all these powers. For \(xh<1\) only a bounded number
of terms can change, and \(h\sqrt{x}\ll1\) controls the change
of normalization. This proves the lemma including \(x=1\).
\end{proof}

Define
\begin{equation}\label{eq:UX}
 \whr(s)=\int_0^1e^{-isv}\rho(v)\,dv,\qquad
 U_I(u)=\int_I e^{iu\tau}P(\tau)w(\tau/L)\whr(h\tau/L)\,d\tau.
\end{equation}
For an interval or union of intervals let \(V_I=U_I\) in
the Steinhaus model and \(V_I=2\Re U_I\) in the Rademacher model,
using only positive frequencies in the latter. Then
\begin{equation}\label{eq:full}
        Y_X^h=
          \begin{cases}
           U_\R,&\iota=0,\\
           V_{[0,\infty)},&\iota=1 .
          \end{cases}
\end{equation}
In fact the product is the absolutely convergent Dirichlet series
over the integers with prime factors at most \(X\), on the line
of real part \(1/2\). The inverse transform of \(w(\tau/L)\)
in our convention is \(L e^{-Lu/2}\one_{\{u>0\}}\).
This supplies \(L X^{-u/2}\) after translation by
\(\log n/L\) and multiplication by \(1/\sqrt n\). The smoothing
settles endpoint conventions and gives absolute convergence of
the integral. Every coefficient needed up to \(X\) is present.
For signs the frequencies on opposite sides are conjugate.

\subsection{High frequencies}

Put \(B_X=L^{1+q^2}\). For some \(\delta>0\), for all \(K\ge1\),
\begin{equation}\label{eq:tail}
   \|U_{[KL,\infty)}\|_{[r]}
           \ll B_X^{1/r}(K^{-\delta}+L^{-\delta}),
\end{equation}
and the same holds on the negative side for Steinhaus.
To prove this, take \(N\ge1\) and divide \([NL,2NL]\) into
intervals of length \(L\) with possibly one shorter interval,
which may be extended by a zero weight. The weight in
\eqref{eq:UX} has modulus at most
\(C_j N^{-1}(1+hN)^{-j}\) for each fixed \(j\ge1\).
Remove this bound and call the resulting supremum norms \(x_i\).
By \eqref{eq:single},
\(\EE x_i^r\ll B_X\log^C(4+N)\). Group the intervals according
to the parity of their index. Two distinct intervals of the
same parity are separated by at least \(L\). The proof of
\eqref{eq:mfull}, with \(W=L\), and then
\eqref{eq:unbalanced} yield
\[
  \EE x_i^{r-1}x_j\ll B_X L^{-\delta}\log^C(4+N)
\]
for such pairs. These estimates only require bounds on the
two intervals themselves and their separation. In particular
the gap may exceed \(L\). On each class Jensen's inequality gives
\[
       \left(\frac1N\sum_i x_i\right)^r
              \ll_r \frac1{N^2}\sum_{i,j} x_i^{r-1}x_j .
\]
Thus the moment for this whole frequency range is at most
\[
      C B_X (N^{-1}+L^{-\delta})
             \log^C(4+N)(1+hN)^{-r}.
\]
Sum the \(r\)-th roots over \(N=2^j K\), \(j\ge0\).
The second term costs at most a power of \(\log L\) in
addition to the power saving, proving \eqref{eq:tail}
with a smaller \(\delta\).

\subsection{The end at zero for signs}

Write \(A_X=L^{q^2+a}\), so \(B_X=A_X L^{1-a}\).
For \(1\le W\le L\), \eqref{eq:single} gives, also on
any subinterval with the same bound,
\begin{equation}\label{eq:ring}
               \EE\|U_{[W,2W]}\|^r\ll A_X W^{1-a}.
\end{equation}
One may set the weight to zero on the complement of the
subinterval. For \([0,1]\) the bound is \(O(A_X)\) by
\eqref{eq:shortP}. Minkowski on dyadic intervals gives
\begin{equation}\label{eq:originbound}
  \|U_{[0,W]}\|_{[r]}
 \ll A_X^{1/r}\log(2W)\max(1,W^{(1-a)/r}).
\end{equation}
For fixed \(a<1\) the logarithm may be dropped by geometric
summation. For fixed \(a>1\), \eqref{eq:ring} and
\eqref{eq:tail} give
\begin{equation}\label{eq:origintail}
        \|U_{[W,\infty)}\|_{[r]}
             \ll A_X^{1/r} W^{-(a-1)/r}.
\end{equation}

For \(q\) sufficiently close to \(q_0\) we need an estimate
for adding an interval to the whole part on its left. For
\(W\le L\) and a test as in \eqref{eq:H}, \(K=1\), we have
\begin{equation}\label{eq:join}
 \left|\EE\bH(V_{[0,2W]})-\EE\bH(V_{[0,W]})
                         -\EE\bH(V_{[W,2W]})\right|
                   \ll A_X W^{1-a-\delta}.
\end{equation}
Here and below the same estimates apply to \(U\) in place of
\(V\), since composition with twice the real part preserves
\eqref{eq:H} up to a constant.

To prove this choose a compact neighbourhood of \(q_0\) inside
\((1,2)\). The mixed estimate of Lemma~\ref{lem:mixed} needs
no distance from zero there. For large \(W\) remove a middle
interval of length \(W^{1-\eta}\) centred at \(W\). For the
remaining left and right intervals use \eqref{eq:mixed} at
\(V=W\), with the smaller primes bounded by the supremum of
their product on \([0,2W]\). By \eqref{eq:shortP} and
Lemma~\ref{lem:ratio} this last cost in the \(r\)-th moment
is \(O((L/W)^{q^2+a})\). Thus the mixed bound is
\(O(A_X W^{1-a-\delta_1})\) for some uniform \(\delta_1>0\).
The removed part by \eqref{eq:single} has \(r\)-th moment
\(O(A_X W^{1-a-\eta})\), since its distance from zero is
comparable to \(W\). All the marginal moments are at most
\[
  C A_X W^{1-a}\log^r(2W)\max(1,W^{a-1})
\]
by \eqref{eq:originbound} and \eqref{eq:ring}. Apply
\eqref{eq:unbalanced} and the restoration argument in the proof
of Proposition~\ref{prop:add}. The losses above the scale
\(A_XW^{1-a}\) are at most a fixed power of
\(\log(2W)\max(1,W^{a-1})\). Shrinking the neighbourhood of
\(q_0\) gives \eqref{eq:join}. We can and do take it small
enough that \(|1-a|<\delta/2\) there. For bounded \(W\ge1\)
the estimate follows directly.

\subsection{A partition with logarithmic precision}

We give a useful consequence for the probability calculation.
For Steinhaus take \(q\) in any compact subset of \(q>1\).
For Rademacher take \(q\) in a compact subset of
\((1,q_0+\eps_0)\), with \(\eps_0>0\) small enough for
\eqref{eq:join} above \(q_0\), and \(q_0+\eps_0<2\).
Use the scale
\[
  B_X^*=\begin{cases}
           B_X,&\iota=0,\\
           \max(A_X,B_X),&\iota=1.
         \end{cases}
\] For any prescribed \(J>0\)
choose
\begin{equation}\label{eq:scales}
      K=\lceil\ell^{A_0}\rceil,\quad H=\ell^{A_1},\quad
      R=L/2^j\in[\ell^{A_2},2\ell^{A_2})
\end{equation}
with sufficiently large positive exponents, in this order.
Use \(R\) only for Rademacher. In the following partitions,
subdivide each specified interval into lengths between \(H\)
and \(2H\).
\begin{itemize}
\item For Steinhaus use the intervals of length \(L\) with
endpoints at multiples of \(L\) in \([-KL,KL]\).
\item For signs use \([L,2L],\ldots,[(K-1)L,KL]\) and
the dyadic intervals \([W,2W]\) from \(R\) to \(L\).
Keep \([0,R]\) as one extra interval without subdivision.
\end{itemize}
Denote the resulting family by \(\bI\). For every \(\bH\)
as in \eqref{eq:H} with test constant one,
\begin{equation}\label{eq:partition}
           \EE\bH(Y_X)=
            \sum_{I\in\bI}\EE\bH(V_I)+O_J(B_X^*\ell^{-J}).
\end{equation}

Here are details on the accumulation of errors.
First \(\|Y_X^h\|_{[r]}\ll (B_X^*)^{1/r}\ell\) by
\eqref{eq:single}, \eqref{eq:tail} and
\eqref{eq:originbound}. By Lemma~\ref{lem:smooth} and \eqref{eq:tail}
one can replace \(Y_X\) by the integral cut at \(KL\) with
cost \(O_J(B_X^*\ell^{-J})\) by \eqref{eq:H} and H\"older's
inequality, taking \(A_0\) large. Here
\(L^r/B_X=L^{-(q-1)^2}\).

Separate the intervals of length \(L\) first, including
\([0,L]\) for signs. Trim each internal endpoint by a total
length \(L^{1-\eta}\), losing a power of \(L\) by
\eqref{eq:single}. For signs these cuts are at distance at least
\(L/2\) from zero. The remaining intervals satisfy
\eqref{eq:mixed} at \(V=L\), including the one at zero when
present. The prime 2 below \(y=e\) has bounded factors.
Thus each pair has mixed moment at most
\(B_X L^{-\delta}\log^C(4+K)\). The marginal moments are
\(O(B_X^*\ell^C)\) by the same bounds as for the full integral.
Use \eqref{eq:unbalanced} and add the intervals successively by
\eqref{eq:twoH}, bounding a power \(r-1\) of a sum of norms
by the sum of those powers times \((2K)^{r-2}\).
Any fixed power of \(K\) or \(\ell\) is absorbed by the saving
in \(L\). The same applies to the restoration of endpoints.

For signs, use \eqref{eq:join} down to \(R\).
For \(q\) below the neighbourhood used in its proof the same
estimate holds uniformly on the remaining compact range, since
\(q<2\) and there is no loss from \(W^{a-1}\).
We have \(A_X W^{1-a}\le B_X^*\) for \(1\le W\le L\).
Thus the total cost of the joins is \(O(B_X^* R^{-\delta})\)
by geometric summation. Finally, the subdivisions cost at most
\[
         O(B_X^* H^{-\delta}(K\log^C(4+K)+\ell))
\]
by \eqref{eq:add} and \eqref{eq:ring}. This proves
\eqref{eq:partition} with uniform errors in the stated compact
ranges. All larger choices of \(A_2\) are allowed after
\(A_0,A_1\) are fixed.

%% file: regular.tex
\section{The common law away from zero}\label{sec:regular}

\subsection{Existence of the measure on endpoint ratios}

We first prove \eqref{eq:nu}. For a Lipschitz function \(h_1\)
on \([0,1]\) let
\[
          \bH(z)=\|z\|^r h_1(|z(1)|/\|z\|),\qquad \bH(0)=0
\]
on complex paths, using \([0,1]\) for the time interval.
This satisfies \eqref{eq:H}. Indeed, if \(\|z\|\ge\|z'\|>0\),
the two arguments of \(h_1\) differ by at most
\(2\|z-z'\|/\|z\|\). Use the Steinhaus model on \([0,L]\)
in the frequency variable with weight one in \eqref{eq:Z}.
For an interval \([\tau,\tau+H]\) of fixed length, we have
\[
 \frac{\EE\bH(Z_{[\tau,\tau+H]})}{\EE|P(0)|^r}
       =\Et_\tau\bH\left(
                    \int_0^H e^{iu v}R_\tau(v)\,dv\right)
           \ \longrightarrow\ \EE\bH(Z_{q,H}).
\]
Here the test is unchanged by multiplication by \(e^{iu\tau}\)
or a constant phase. The law of \(R_\tau\) under \(\Qt_\tau\)
is independent of \(\tau\). Use Proposition~\ref{prop:ratio}
for the limit.

Partition \([0,L]\) into lengths \(H\), enlarging the last
piece by the remainder, and apply \eqref{eq:add}. The last
piece costs \(O(H L^{q^2})\) by \eqref{eq:single}. Thus all
limit points of
\[
              \frac{\EE\bH(Z_{[0,L]})}{L\EE|P(0)|^r}
\]
lie within \(O(H^{-\delta})\) of
\(H^{-1}\EE\bH(Z_{q,H})\). The sequence is bounded by
\eqref{eq:single}. This proves existence of its limit and
the stated approximation for every \(H\ge1\). Positivity for
\(h_1\ge0\), the bound with \(h_1=1\) and density of Lipschitz
functions give the finite measure \(\nu_q\) and \eqref{eq:nu}.
All bounds for Lipschitz tests are uniform on compact \(q\)-sets
in \((1,\infty)\) and on bounded sets of the Lipschitz norm
including the supremum. The expression at fixed \(H\) is
continuous in \(q\) by the definition of \(G_q\) and its
bounded moments on compact intervals. Consequently \(\nu_q\)
is weakly continuous in \(q\).

\subsection{Evaluation of a frequency interval}

For one interval \(I\) define \(V_I^\theta\) by replacing
\(U_I\) in the definition of \(V_I\) by \(e^{i\theta}U_I\)
with an independent uniform angle. We need the following
asymptotic both with and without this extra angle. In it
\(U_\iota(q,F)\) means \(U_{\st}\) or \(U_{\rd}\) as appropriate.

\begin{lem}\label{lem:block}
Let \(I=[\tau,\tau+H]\), where \(H\to\infty\), \(H=o(L)\)
and \(|\tau|/L\) is bounded. In the sign model assume
\(\tau>0\) and \(H=o(\tau)\). Then
\begin{equation}\label{eq:block}
 \EE \Psi(V_I)^r=
    H\,\EE |P(\tau)|^r |w(\tau/L)|^r
                                  \big(U_\iota(q,F)+o(1)\big).
\end{equation}
The same holds for \(V_I^\theta\) including the angle in the
expectation. Both statements are uniform on compact subsets
of \(q>1\).
\end{lem}
\begin{proof}
First take a fixed length \(h_0\) and consider intervals
\([s,s+h_0]\) inside \(I\). Divide their integrals by \(|P(s)|\)
under \(\Qt_s\). Apart from the factor
\(e^{ius}P(s)/|P(s)|\), they converge in law, along any sequence
with \(s/L\to t\), to \(w(t)Z_{q,h_0}\). This follows from
Proposition~\ref{prop:ratio} and the uniform convergence of the
weight on the subinterval. By the same proposition, the phase
is asymptotically uniform independently of the remaining function.
For a moving \(q\) use a subsequence on which \(q\) converges.

In the Steinhaus case the modulation \(e^{ius}\) does not
affect the maximum of the modulus, and the phase at time one
is still asymptotically uniform. In the Rademacher case both
maxima of \(2\Re(e^{ius}z(u))\), of the positive and the
negative part, tend to \(2\|z\|\) as \(s\to\infty\) for any
continuous \(z\). Indeed, move a maximizer of \(|z|\) by at
most \(2\pi/s\) inside the interval to align the phase with
either sign, losing at most twice the modulus of continuity
on this scale. This is uniform on compact families of continuous
paths, including all constant phase rotations. Taking a further
subsequence with \(e^{is}\) converging gives the uniform angle
at the endpoint as well. Tightness and the moment bounds in
Proposition~\ref{prop:ratio} therefore give for the local
moment, divided by \(\EE|P(s)|^r|w(t)|^r\), the limiting
quantity
\[
     \EE\left[M_{q,h_0}^r
         h_{q,\iota}\left(\frac{|Z_{q,h_0}(1)|}{M_{q,h_0}}\right)\right],
\]
where \(h_{q,\iota}\) is the corresponding angular expectation
inside \eqref{eq:US} or \eqref{eq:UR}. An extra independent
rotation gives the same answer.

By \eqref{eq:PMs} and \eqref{eq:away},
\(\EE|P(s)|^r\sim\EE|P(\tau)|^r\) uniformly over \(s\in I\).
For signs use \(H=o(\tau)\) in the case \(t=0\), and the
nonvanishing of \(\zeta(1+2it)\) elsewhere. Also
\(L^{q^2}B_I\ll\EE|P(\tau)|^r\) in the stated bounded range.
Subdivide \(I\) into lengths \(h_0\) as in the previous
subsection. Equation~\eqref{eq:add} applies, also after
averaging over an extra rotation. In units \(H\EE|P(\tau)|^r\),
the error is \(O(h_0^{-\delta})\), and the enlarged last
piece costs \(O(h_0/H)\). Take \(X\) to infinity and then
\(h_0\) to infinity. Equation~\eqref{eq:nu} proves the lemma.
\end{proof}

\subsection{The integrable ranges}

For \(q\) in a compact subset of the range of \eqref{eq:reg} use
\eqref{eq:partition} with the test \(\Psi^r\). The extra interval
\([0,R]\) for signs costs \(o(B_X)\) by \eqref{eq:originbound}.
For signs restrict first to \(\eps L\le\tau\le T_0L\), and
for phases to \(|\tau|\le T_0L\), with \(0<\eps<1<T_0\)
fixed. In these ranges Lemma~\ref{lem:block}, \eqref{eq:PMs}
and \eqref{eq:away} give, after division by \(B_X\), Riemann
sums for the corresponding integral in \eqref{eq:C}, including
the factors outside it. Here the mesh in \(t=\tau/L\) is at
most \(2H/L\). Intervals crossing the fixed boundaries cost
\(o(B_X)\) by \eqref{eq:single}.

The intervals with \(|\tau|\ge T_0L\) cost in total at most
\[
           C B_X\sum_{n\ge \lfloor T_0\rfloor}
                          n^{-r}\log^C(4+n)
\]
by \eqref{eq:single} and the weight in \eqref{eq:UX}.
For signs the partition intervals from \(R\) to \(\eps L\)
cost \(O_q(B_X\eps^{1-a})\) by summing
\(O(H L^{q^2}(L/\tau)^a)\). In particular all these bounds
apply equally to \(V_I^\theta\). Let \(T_0\to\infty\) and
\(\eps\to0\). We have proved
\(\EE\Psi(Y_X)^r/B_X=C(q,F)+o(1)\). Dividing by \(L^r\)
yields \eqref{eq:reg}. All approximations are uniform on the
given compact set, since the functions in the Riemann sums
are jointly continuous on the truncated range and the discarded
bounds tend uniformly to zero. This also proves continuity of
the coefficient.

\subsection{The coefficient does not vanish}

Here we give a direct lower bound for the Steinhaus terminal
moment that suffices to show
\(\int v^r\,d\nu_q(v)>0\). Take a nonnegative smooth function
\(\varphi\), not identically zero, supported in \((0,1)\).
Bessel's inequality and \(r>2\) give
\begin{equation}\label{eq:bessel}
 \int_0^1|\varphi(u)Y_X^h(u)|^r\,du
 \ge \sum_{0\le 2\pi k\le L}
  \left|\int_0^1 \varphi(u)Y_X^h(u)e^{-2\pi iku}\,du\right|^r.
\end{equation}
For \(\tau=2\pi k\) divide the coefficient on the right by
\(P(\tau)\), and take expectation under \(\Qt_\tau\).
By \eqref{eq:UX} and \eqref{eq:full} this gives
\[
  \int_\R \wh\varphi(-v)\,w((\tau+v)/L)
       \whr(h(\tau+v)/L)\,\Et_\tau R_\tau(v)\,dv ,
\]
where \(\wh\varphi(x)=\int e^{-ixu}\varphi(u)\,du\).
We have \(\Et_\tau |R_\tau(v)|^r=1\) exactly by rotation
invariance. For fixed \(v\), \(\Et_\tau R_\tau(v)\to\EE G_q(v)\).
The last expectation equals
\[
     \exp\left(q\int_0^1(e^{-ivt}-1)\,\frac{dt}t\right)
                    =\EE e^{-ivD_q},
\]
where \(D_q\) is the sum of the points of a Poisson process of
intensity \(q\,dt/t\) on \((0,1]\). The sum is finite almost
surely by its finite mean. The identity follows by truncating
the process away from zero and using the Poisson formula.
Dominated convergence and Fourier inversion give
\(2\pi w(\tau/L)\EE\varphi(D_q)+o(1)\), uniformly for the
indicated \(k\). The expectation is positive. Require exactly
one point above a small cutoff, in an interval of positivity
with room to its right, and use the small mean of the sum
below the cutoff.

Jensen's inequality under \(\Qt_\tau\) now gives a lower
bound \(\gg\EE|P(\tau)|^r\gg L^{q^2}\) in expectation for
each term of \eqref{eq:bessel}. Thus
\(\int_0^1\EE |Y_X(u)|^r\,du\gg B_X\), using
Lemma~\ref{lem:smooth}. If the coefficient for the terminal
modulus in \eqref{eq:reg} were zero, applying that formula
at \(X^u\) would give \(\EE |Y_X(u)|^r/B_X\to0\)
for each fixed \(u>0\). The bound for the maximum in
\eqref{eq:reg} permits dominated convergence, a contradiction.
This proves the claimed positivity.

\subsection{Moving through the critical order}

Suppose \(q\to q_0\) in the sign model. We prove a version
for every \(W_0\le L\) tending to infinity. Put
\[
  I(W_0)=\int_1^{W_0} v^{-a}\,dv,\qquad
  N=\min(\log W_0,1/|1-a|),
\]
with \(N=\log W_0\) at equality. Thus \(I(W_0)\gg N\) by
integrating \(e^{(1-a)t}\) over \(0\le t\le N\).
We claim
\begin{equation}\label{eq:moving}
      \EE\Psi(V_{[0,W_0]})^r=
                  (D(F)+o(1))\,A_X I(W_0).
\end{equation}
Fix \(r_{\max}\) greater than all \(r\) under consideration
and choose \(R=W_0/2^j\) with
\(\log R=N^{1/(2r_{\max})}+O(1)\). In particular
\(R^{|a-1|}=1+o(1)\). Equation~\eqref{eq:originbound} gives
\[
           \EE\|U_{[0,R]}\|^r=o(A_X I(W_0)).
\]
Apply \eqref{eq:join} recursively to the positive frequencies
up to \(W_0\) with the test \(\Psi^r\). The sum of the errors is
\(O(A_X R^{-\delta/2})\). Subdivide each \([W,2W]\) with
\(R\le W<W_0\) in this dyadic partition into lengths between
\(H=\sqrt R\) and \(2H\). By \eqref{eq:add} their total
subdivision error is
\[
     \ll A_X H^{-\delta}\sum_W W^{1-a}
                      \ll A_X H^{-\delta} I(W_0) ,
\]
where the sum is over these dyadic \(W\).

Apply Lemma~\ref{lem:block} and \eqref{eq:away} on each
subinterval. Away from the central piece already removed the
quantity being summed, per unit frequency at \(v\), is
\begin{equation}\label{eq:transdensity}
 A_X v^{-a}
 \left[\, U_{\rd}(q,F)|w(t)|^r
               \beta_{\rd}(q,t)|t\zeta(1+2it)|^a+o(1)\,\right],
                 \qquad t=v/L .
\end{equation}
The error is uniform. The term in brackets before the error
extends continuously to \(t=0\) and is jointly continuous for
\(q\) near \(q_0\). On a subinterval \(v^{-a}\) varies by
a relative \(O(H/R)\). Thus we may integrate
\eqref{eq:transdensity}. The proportion of the measure
\(v^{-a}\,dv/I(W_0)\) on \([1,W_0]\) below \(R\) is
\(O(\log R/I(W_0))=o(1)\). For every fixed \(\eps>0\) the
proportion above \(\eps L\) is at most that above \(\eps W_0\),
which is \(O_\eps(W_0^{1-a}/I(W_0))=O_\eps(1/N)\).
For the last equality integrate \(e^{-(1-a)t}\) up to \(N\).
As \(|t\zeta(1+2it)|\to1/2\), the limiting coefficient is
exactly \(D(F)\). This proves \eqref{eq:moving}.

Now take \(W_0=L\) and put \(I_X=I(L)\), so
\(A_X I_X=B_X b_q(L)\) and \(b_q(L)\gg N\to\infty\).
This argument also bounds the moment of the maximum on the
part up to \(L\) by \(O(A_X I_X)\). The higher frequencies
cost \(O(B_X)=o(A_X I_X)\) in \(r\)-th moment by
\eqref{eq:tail}. The smoothing error is smaller still.
Use \eqref{eq:H} and H\"older's inequality to restore both
terms and divide by \(L^r\). This proves \eqref{eq:trans}
for every \(q\to q_0\).

%% file: origin.tex
\section{The real profile above the transition}\label{sec:origin}

Let \(q>q_0\) be fixed and use the sign model.
Put \(P_0=P(0)>0\). For any random bounded path \(Z\)
depending on the prime signs,
\begin{equation}\label{eq:divide}
          \Et_0\|Z/P_0\|^r
                 =\frac{\EE\|Z\|^r}{\EE P_0^r}.
\end{equation}
By \eqref{eq:PMr}, the denominator is asymptotic to
\(\alpha(r)A_X\). We will show under \(\Qt_0\) that
\begin{equation}\label{eq:realweak}
                  Y_X/P_0\CLT Y^0
\end{equation}
in the uniform norm on \([0,1]\), with uniformly integrable
\(r\)-th powers of the norms. As usual we may work along any
sequence of \(X\)'s inside the closed separable subspace
generated by the continuous paths and the countably many
finite supports of the laws of \(Y_X\).

\subsection{Convergence}

For fixed \(V\ge1\), Proposition~\ref{prop:ratio} gives
\[
  \frac{U_{[-V,V]}(u)}{P_0}\CLT
            w(0)\int_{-V}^V e^{iuv}G_r^0(iv)\,dv
\]
on every bounded interval of \(u\), with convergence of all
positive moments of the norm. The same holds for any subinterval
in frequency. Now \eqref{eq:ring} and \eqref{eq:divide} show
that a limiting integral on \(V\le |v|\le 2V\) has norm
in \(r\)-th mean bounded by \(O(V^{-(a-1)/r})\), also for
subintervals. Summing over dyadic \(V\) proves the asserted
locally uniform convergence almost surely and in \(r\)-th
mean in \eqref{eq:Y0}. The limit is continuous and real.
For the original ratio, \eqref{eq:origintail},
Lemma~\ref{lem:smooth} and \eqref{eq:divide} give the same
uniform approximation on \([0,1]\) up to an error tending
to zero with \(X\). This proves \eqref{eq:realweak} by
approximation, and uniform integrability by first retaining
a fixed \(V\). In particular \eqref{eq:divide} applied to
\(\Psi\) gives \eqref{eq:high}.

The moment calculation is uniform on every compact subinterval
of \(q>q_0\). Indeed the approximation at a fixed \(V\)
works for any sequence of \(q\)'s converging in that interval.
Continuous tests \(\Psi^r\) of the truncated path depend
continuously on \(r\), with a common polynomial bound.
The errors in \(r\)-th mean tend uniformly to zero as
\(V\to\infty\), since \(a-1\) is bounded away from zero.
Use \eqref{eq:H} and H\"older's inequality to compare expectations.
The same reasoning shows that \(C_0(q,F)\) is continuous.

\subsection{Both signs have positive coefficients}

We prove the stronger equivalence of the terminal law to
Lebesgue measure. First, almost surely, \(Y^0\) is zero on
\((-\infty,0]\) and is not identically zero on any interval
\((0,b)\), \(b>0\). For \(\Re z\ge-1\) the variance of the
real part of the Gaussian integral and the modulus of the
drift in \eqref{eq:G0} are \(O_r(\log(2+|z|))\), since
\(|e^{-zt}-1|\ll\min(1,|z|t)\) on \(0\le t\le1\).
Thus the second moment of \(G_r^0(z)\) is bounded by a
polynomial. Integrating with a sufficiently high inverse
polynomial weight and using the submean inequality in discs
of radius \(1/2\) gives almost surely, for a deterministic
\(C_r\) and a random implied constant,
\[
     |G_r^0(z)|\ll (1+|z|)^{C_r}
                 \quad(\Re z\ge0),\qquad
     \log G_r^0(2^k)=O_r(k)\quad(k\to\infty).
\]
The second statement follows directly from the Gaussian tail
and Borel--Cantelli.

Take an integer \(m>C_r+4\) and define
\[
  Q_m(u)=\frac{1}{2\pi}\int_\R
                    \frac{e^{iuv}G_r^0(iv)}{(1+iv)^m}\,dv .
\]
This is bounded and continuous by absolute convergence.
Closing the line to the right by semicircles gives \(Q_m(u)=0\)
for \(u\le0\), and for real \(s>0\),
\[
 \int_0^\infty e^{-su}Q_m(u)\,du
   = \frac{1}{2\pi}\int_\R
          \frac{G_r^0(iv)}{(1+iv)^m(s-iv)}\,dv
   =\frac{G_r^0(s)}{(1+s)^m}.
\]
In distributions \((1+\partial_u)^m Q_m=Y^0/2\), by
differentiating truncated integrals before passing to the locally
uniform limit. Hence \(Y^0=0\) on the negative axis and at zero.
If it vanished also on \((0,b)\), then \(e^u Q_m(u)\) would be
a polynomial there and on the entire interval \((-\infty,b)\),
so would vanish there. The Laplace integral would decay at least
as fast as \(O(e^{-bs}/s)\), impossible at \(s=2^k\).

Translate the noise \(dW(t)\) by \(\lambda\sqrt t\,h_1(t)\,dt\),
where \(h_1\) is real and smooth, supported in a compact subset
of \((1/2,1)\), with integral zero. For each fixed
\(\lambda\in\R\) this gives an equivalent probability law,
by shifting the one Gaussian coordinate in this direction.
The multiplier on the transform is
\(\exp(\lambda\int e^{-zt}h_1(t)\,dt)\). Expanding it first
in the absolutely convergent inversion for \(Q_m\) gives
convolutions with \(h_1^{*j}\) with coefficients
\(\lambda^j/j!\). Differentiate in distributions as above.
The series is locally finite by the support condition. Thus
\(Y^0\) on \([0,1/2]\) is unchanged and the value at 1 becomes
\[
                  Y^0(1)+\lambda
                    \int h_1(t)Y^0(1-t)\,dt .
\]
All statements hold almost surely for each fixed translation.

Take a countable dense family of such tests, for example
differences of smooth unit-mass bumps at rational centres
and rational widths decreasing to zero. Since \(Y^0\) is
continuous, zero at zero and nonconstant on \([0,1/2]\),
the events on which the displayed coefficient is nonzero
cover a set of full probability. For each fixed test that event
is invariant under its translations up to null sets. On an
event of positive probability in this family, average the
translated law restricted to the event against a strictly
positive Gaussian density in \(\lambda\). The average is
equivalent to the original restricted law, and by Fubini its
projection at 1 is equivalent to Lebesgue measure since the
affine coefficient is nonzero. Taking the countable union
proves the claim. In particular both signs occur with positive
probability, giving all the positivity assertions remaining in
Theorem~\ref{th:moment}.

\subsection{Matching the moment coefficients}

Let \(q_j\to q_0\) strictly from one side. Choose \(X_j\to\infty\)
so large that at the fixed \(q_j\) the coefficient in
\eqref{eq:reg} or \eqref{eq:high}, as appropriate, has error
at most \(1/j\), and \(|a_j-1|\log\log X_j\ge j\), where
\(a_j=q_j(q_j-1)\). Divide the result by
\(L^{(q_j-1)^2} b_{q_j}(L)\) with \(L=\log X_j\).
On one hand the quotient tends to \(D(F)\) by
\eqref{eq:trans}. On the other the quotient is
\[
  \frac{|a_j-1|}{1-e^{-|a_j-1|\log L}}\,
            \big(C_{\rm side}(q_j,F)+O(1/j)\big),
\]
where \(C_{\rm side}\) is \(C\) or \(C_0\). This proves
\eqref{eq:match}. The uniform statement following
Theorem~\ref{th:moment} now follows by testing every sequence
of \(q\)'s tending to a point of the compact set.

%% file: local.tex
\section{A local calculation for a growing frequency interval}\label{sec:local}

The moment estimates have reduced the problem to integrals on
short frequency intervals. For probabilities we need a local
estimate for the logarithm of the product jointly with each
integral. The change of measure and the normal density factor
are familiar from precise deviations, as in F\'eray, M\'eliot
and Nikeghbali \cite[Theorem 4.3 and Lemma 4.7]{FMN}.
Here we give the joint calculation, including the angle of the
product and the two maxima.

Let \(q\) range over a compact subset of \((1,\infty)\).
Fix a nonnegative Lipschitz function \(f_1\) on
\([0,\infty)\) that vanishes near zero and is constant for all
sufficiently large arguments. Put
\begin{equation}\label{eq:test}
   I_{f_1}=\int_0^\infty f_1(x)x^{-1-r}\,dx,\qquad
   \bH_M(z)=M^r f_1(\Psi(z)/M)\quad(M>0).
\end{equation}
This satisfies \eqref{eq:H} uniformly in \(M\), since a nonzero
difference requires the larger norm to be at least a constant
times \(M\). Write \(s=\log M\). For \(0\le d\le\ell\) let
\begin{equation}\label{eq:normal}
 \mu_d=q\ell+(q-1/2)d,\quad v_d=(\ell+d)/2,\quad
 p_d(s)=\frac{\exp(-(s-\mu_d)^2/(2v_d))}{\sqrt{2\pi v_d}} .
\end{equation}

\begin{prop}\label{prop:local}
Let \(A_0,A_1,J>0\) be fixed, and \(I=[\tau,\tau+H_1]\)
with \(0<H_1\le 2\ell^{A_1}\) and \(|\tau|\le 2L\ell^{A_0}\).
Use any one of the following conventions.
\begin{enumerate}[label=(\roman*)]
\item For Steinhaus use \(d=0\).
\item For Rademacher with \(\tau\ge\ell^{A_2}\), use
\(d=\log^+(L/\tau)\). Here \(A_2\) must be sufficiently large
depending on \(A_0,A_1,J,q\).
\item For Rademacher with \(\tau=0\), use \(d=\ell\) and
set \(\theta=0\) in \(V_I^\theta\).
\end{enumerate}
In (i) and (ii), \(\theta\) is independent and uniform.
Uniformly for \(M>0\),
\begin{equation}\label{eq:local}
   \EE\bH_M(V_I)=
       (I_{f_1}+o(1))\,p_d(s)\,\EE\Psi(V_I^\theta)^r
                   + O(\ell^{-J}\EE|P(\tau)|^r).
\end{equation}
The errors are uniform in \(q\) on the given compact set.
Their constants may depend on this set and the fixed parameters
and tests.
\end{prop}

\subsection{Discarding some primes from the ratio}

Write \(D=\log|P(\tau)|-s\) and let \(\phi\) be the imaginary
part of the power series logarithm of \(P(\tau)\), zero in
case (iii). Put
\[
  Z(u)= e^{iu\tau}\int_0^{H_1} e^{iuv}R_\tau(v)
      w((\tau+v)/L)\whr(h(\tau+v)/L)\,dv
\]
and let \(T_\phi(z)=e^{i\phi}z\) for phases and
\(T_\phi(z)=2\Re(e^{i\phi}z)\) for signs. Dividing the left
side of \eqref{eq:local} by \(\EE|P(\tau)|^r\) gives
\begin{equation}\label{eq:localchange}
   \Et_\tau K(D,\phi,Z),\qquad
   K(x,\phi,z)=e^{-rx} f_1\big(e^x\Psi(T_\phi z)\big).
\end{equation}
The bound \eqref{eq:H} holds for \(K\) as a function of \(z\)
uniformly in \(x,\phi\). As a function of \(x,\phi\), its
supremum and Lipschitz constant are \(O(\|z\|^r)\).
Indeed below the support of \(f_1\) the function is zero,
and elsewhere \(e^{-x}\ll\|z\|\), with an implied constant
depending only on the tests. One can differentiate almost
everywhere along each variable to get the bounds.

Take \(y=\exp(L/\ell^B)\), \(B>A_1+1\), and replace \(R_\tau\)
in \(Z\) by \(R_{>y,\tau}\), writing the result as \(Z'\).
For each fixed \(m\ge1\), by Lemma~\ref{lem:ratio} applied
separately to the two prime sets,
\begin{equation}\label{eq:drop}
 \Et_\tau(\|Z\|^m+\|Z'\|^m)\ll_m\ell^{C_m},\qquad
       \Et_\tau\|Z-Z'\|^m\ll_m\ell^{-Bm+C_m}.
\end{equation}
The exponents \(C_m\) are independent of \(B\).
Thus the change in \eqref{eq:localchange} is \(O(\ell^{-J})\)
if \(B\) is sufficiently large, by H\"older's inequality.
The same is true of the angular moment under \(\Qt_\tau\)
with an independent angle in (i) and (ii), and with angle zero
in (iii). We keep all primes in \(D,\phi\).
In (ii) we may choose \(A_2\) after \(B\).

\subsection{The means and the covariance matrix}

Let \(E=\{e^\ell<p\le y\}\), and write
\(D=U+D'-s,\ \phi=V+\phi'\), with \(U,V\) the real and
imaginary parts of \(\log P_E(\tau)\), respectively.
Then \((U,V)\) is independent under \(\Qt_\tau\) of
\((D',\phi',Z')\). In (iii) omit \(V\). For any fixed \(m>0\),
\begin{equation}\label{eq:Dprime}
               \Et_\tau e^{m|D'|}\ll_{m,B}\ell^{C_{m,B}}.
\end{equation}
This follows by \eqref{eq:localprod} applied with the additional
powers \(m,-m\), since off \(E\) the sum of reciprocal primes
is \(O_B(\log\ell)\).

Under the changed law, the mean of the real part of each
local logarithm, and the two variances, respectively, are
\begin{align*}
 &\frac{q+\iota(q-1/2)\cos(2\tau t_p)}p+O_q(p^{-3/2}),\\
 &\frac{1+\iota\cos(2\tau t_p)}{2p}+O_q(p^{-3/2}),\qquad
  \frac{1-\iota\cos(2\tau t_p)}{2p}+O_q(p^{-3/2}).
\end{align*}
The covariance is \(-\iota\sin(2\tau t_p)/(2p)+O_q(p^{-3/2})\).
Use the expansions in Proposition~\ref{prop:ratio}, including
the quadratic term of the logarithm in the mean.

Consequently by \eqref{eq:prme} and \eqref{eq:prsin} we have
\begin{align}
  \Et_\tau U&=\mu_d+O(\log\ell),&
  \Var_{\Qt_\tau} U&=v_d+O(\log\ell),\label{eq:UV1}\\
  \Cov_{\Qt_\tau}(U,V)&=O(1),&
  \Var_{\Qt_\tau} V&=(\ell-d)/2+O(\log\ell).\label{eq:UV2}
\end{align}
The constants here may depend on \(B,A_0,q\), independently
of \(A_2\). For the covariance use the bound for a sine sum
in the range \(\log p>\ell\). Thus in (i) and (ii) the variance
of \(V\) is at least any prescribed constant times \(\log\ell\)
for large \(X\), in (ii) by choosing \(A_2\) large enough.

\subsection{Local integration and the angle}

Replace the centred vector from \(E\) by a centred Gaussian
with the same covariance, keeping the means. This changes
\(\Et_\tau K(D,\phi,Z')\) by \(O(\ell^{-J})\). Here are details
giving the precision uniformly in \(s\). Conditional on the
other primes, smooth \(K\) in its first two variables by a
compactly supported smooth probability density at scale
\(\ell^{-C'}\), in (iii) in its first variable alone.
The cost is \(O(\ell^{-C'}\|Z'\|^r)\), and third derivatives
are \(O(\ell^{3C'}\|Z'\|^r)\). Replace the independent vectors
one at a time by independent normals with matching first two
moments. Taylor's formula through order two bounds the error
by the derivative bound times
\[
             O\left(\sum_{p> e^\ell}p^{-3/2}\right)
                       =O(e^{-\ell/2}),
\]
using also the corresponding third absolute moments of the
normal vectors. Undo the smoothing and use \eqref{eq:drop},
taking \(C'\) large in terms of \(J\). This proves the claimed
replacement.

In (i) and (ii), conditional on the Gaussian first coordinate,
the variance of the second is \(\Var_{\Qt_\tau} V-O(1/\ell)\)
by \eqref{eq:UV1}--\eqref{eq:UV2}. A normal with mean arbitrary
and variance \(v\ge1\) reduced modulo \(2\pi\) has density
within \(O(e^{-v/2})\) of the uniform density, by summing
its nonconstant Fourier coefficients. Thus we can replace the
angle by an independent uniform \(\theta\), including the shift
\(\phi'\), with an overall error \(O(\ell^{-J})\).
Use the bound \(O(\|Z'\|^r)\) and choose \(A_2\) in (ii)
to give the required power. The real case (iii) already has
the correct angle zero.

For the remaining normal integral we may restrict to
\[
    |D'|\le C_1\log\ell,\quad \|Z'\|\le\ell^{C_1},\qquad
                   |x|\le C_2\log\ell
\]
where \(x=U+D'-s\) after Gaussian replacement. The first
two restrictions cost \(O(\ell^{-J})\) by \eqref{eq:drop},
\eqref{eq:Dprime}, Markov and Cauchy--Schwarz, for \(C_1\)
large enough. For the third, at the negative end \(K\) is
zero once \(C_2>C_1+1\), and at the positive end it is bounded
by \(O(e^{-rx})\). Take \(C_2\) sufficiently large. On this
range the density of \(x\) is
\[
                  (1+o(1))\,p_d(s)
       \quad\text{if}\quad |s-\mu_d|\le\sqrt\ell\log\ell .
\]
Indeed, a displacement of \(O(\log\ell)\) in the mean or
argument and an \(O(\log\ell)\) error in a variance comparable
to \(\ell\) change the log density by \(o(1)\) there. Outside
this range both the density on the restricted interval and
\(p_d(s)\) are smaller than every inverse power of \(\ell\).
This suffices even after multiplication by the polynomial
bounds in \eqref{eq:drop}.

Finally
\[
   \int_\R K(x,\theta,Z')\,dx
                   = I_{f_1}\,\Psi(T_\theta Z')^r
\]
by substitution, also when the right side is zero. Restoring
the discarded ranges costs \(O(\ell^{-J})\) after multiplication
by \(p_d(s)\), by the same bounds. Replace \(Z'\) by \(Z\)
using \eqref{eq:drop}. In (i) and (ii) inserting the phase
of \(P(\tau)\) into an independent uniform rotation has no
effect. In (iii) \(P(0)\) is positive. Multiplication by
\(\EE|P(\tau)|^r\) therefore converts the remaining angular
moment to \(\EE\Psi(V_I^\theta)^r\), proving
Proposition~\ref{prop:local}.

%% file: probabilities.tex
\section{Summing the local probabilities}\label{sec:prob}

With \(m\) the level for \(T_X\), take
\[
              M=Lm,\qquad s=\log M .
\]
Then \(\EE\bH_M(Y_X)=M^r\EE f_1(T_X/m)\).
We first prove the probability formulas with
\(\EE f_1(T_X/m)\) in place of the probability and with
\(1/r\) replaced by \(I_{f_1}\), using \(r=r_0\) in
Theorem~\ref{th:gap} only along sequences with limit
\(c_*\in[c_-,c_+]\). In the two exterior ranges we will
deduce \eqref{eq:gap} directly from Theorem~\ref{th:ld}
for the indicator. All the tests here are nonnegative.

\subsection{Dominance of zero}

For \(q\) in any compact subset of \(q>q_0\) in the sign
model, take \(R=\ell^{A_2}\)
with \(A_2\) large. By \eqref{eq:origintail},
Lemma~\ref{lem:smooth} and \eqref{eq:H}, one has uniformly in
\(M\)
\[
 \EE\bH_M(Y_X)
      =\EE\bH_M(V_{[0,R]})+o(A_X/\sqrt\ell).
\]
Indeed the \(r\)-th mean norm of the omitted part divided
by \(A_X^{1/r}\) is \(O(R^{-(a-1)/r}+L A_X^{-1/r})\),
which can be made \(o(\ell^{-1/2})\).
Also \(\EE\Psi(V_{[0,R]})^r/A_X\to C_0(q,F)\) by the same
estimate and Section~\ref{sec:origin}. Use case (iii) of
Proposition~\ref{prop:local}, with its length exponent \(A_1\)
chosen to cover \(R\). For \(s=(r-1/2)\ell+b\),
\[
 \EE\bH_M(Y_X)=
      (I_{f_1} C_0(q,F)+o(1)) A_X
                         \frac{e^{-b^2/(2\ell)}}{\sqrt{2\pi\ell}}
\]
uniformly for \(|b|\le A\sqrt\ell\). Since
\(A_X M^{-r}=L^{-r^2/2}e^{-rb}\), this gives the claimed
version of \eqref{eq:ldhigh}.

\subsection{The integrable ranges}

For the ranges of \eqref{eq:reg} use \eqref{eq:partition} with
precision \(J=2\), and then Proposition~\ref{prop:local}.
Use the compact ranges in Section~\ref{sec:fourier}, so the
same reduction is valid for signs on both sides near \(q_0\).
Write \(\tau_I\) for the left endpoint of a partition interval
and \(d_I\) for the corresponding \(d\) in
Proposition~\ref{prop:local}. The sum of \(\EE|P(\tau_I)|^r\)
over the regular intervals is
\(O(B_X^*(K+\ell)\log^C(4+K))\) by \eqref{eq:shortP} with
\(V=1\), summing on the dyadic intervals for signs.
At the extra central interval \(\EE P(0)^r\ll B_X^*\).
Thus take the precision parameter of
Proposition~\ref{prop:local} larger than \(A_0+5\), and then
\(A_2\) large in terms of it and \(A_0,A_1\).
The central case (iii) can use its own length parameter
and cutoff for the discarded primes. This gives
\begin{equation}\label{eq:applylocal}
 \EE\bH_M(Y_X)=
     (I_{f_1}+o(1))\sum_{I\in\bI}p_{d_I}(s)\,\EE\Psi(V_I^\theta)^r
                                  +O(B_X^*\ell^{-2}).
\end{equation}
The relative error in front of the sum is uniform by
nonnegativity.

Take \(s=q\ell+b\), \(|b|\le A\sqrt\ell\). On compact ranges
of \(\tau_I/L\), bounded away from zero in the sign model,
\(d_I=O(1)\), so
\[
  p_{d_I}(s)=(1+o(1))\frac{e^{-b^2/\ell}}{\sqrt{\pi\ell}}
\]
uniformly there. Everywhere \(p_{d_I}(s)\ll\ell^{-1/2}\).
The Riemann sums and the end estimates of
Section~\ref{sec:regular} therefore give
\[
  \EE\bH_M(Y_X)
      =(I_{f_1} C(q,F)+o(1)) B_X
                       \frac{e^{-b^2/\ell}}{\sqrt{\pi\ell}}
\]
in the ranges of \eqref{eq:reg}. Here
\(B_X M^{-r}=L^{1-q^2}e^{-rb}\), which gives the version of
\eqref{eq:ldreg} for the test \(f_1\).

\subsection{The role of the order in the local density}

We turn to Theorem~\ref{th:gap}. To allow \(c\) to move, it
suffices to prove \eqref{eq:gap} along any sequence converging
to \(c_*>0\). Set \(q=q_*(c)\) as in \eqref{eq:qstar},
\(r=2q\), \(m=L^c\), \(s=(1+c)\ell\). Indicate \(q\) in
the notation for the density \(p_{q,d}\) of \eqref{eq:normal}.
We first suppose \(c_-\le c_*\le c_+\), so \(q\to q_0\).
The identity
\begin{equation}\label{eq:cancel}
 L^{1+q^2}e^{(a-1)d-2qs}p_{q,d}(s)
  =\frac{L e^{-d}}{\sqrt{\pi(\ell+d)}}
                \exp\left(-\frac{(s+d/2)^2}{\ell+d}\right)
\end{equation}
follows by expanding the square. In particular this expression
is independent of \(q\). We shall use the moving \(q\) to make
the error terms small relative to the answer, then use
\eqref{eq:cancel} to evaluate the integral at the single order
\(q_0\).

Put
\[
  \bJ=B_X\int_0^\ell e^{(a-1)d}p_{q,d}(s)\,dd,\qquad
  w_*=\min(\sqrt\ell,1/|1-a|),
\]
taking \(w_*=\sqrt\ell\) at equality. Then
\begin{equation}\label{eq:lowerJ}
                 \bJ\gg B_X^* w_*/\sqrt\ell,\qquad w_*\to\infty .
\end{equation}
Indeed when \(c<c_-\), the normal density as a function of
\(s\) is evaluated at its mean for \(d=0\). For \(c>c_+\)
the same holds at \(d=\ell\). In the remaining case take
\(d=(s-q_0\ell)/\kappa\) inside the interval. Within distance
\(w_*\) of the indicated point the density is \(\gg1/\sqrt\ell\)
and \(B_X e^{(a-1)d}\gg B_X^*\). This proves the bound.
\subsection{The complete integral over frequency scales}

We show that the sum on the right of \eqref{eq:applylocal}
is \((D(F)+o(1))\bJ\). The intervals from \(L\) upwards cost
\(O(B_X/\sqrt\ell)=o(\bJ)\) by the summable estimate of
Section~\ref{sec:regular}. For the intervals from \(R\) to \(L\)
apply \eqref{eq:block} with the independent angle and
\eqref{eq:transdensity}. Writing \(v=\tau_I\in[R,L)\),
the term is
\[
  A_X v^{-a}|I| p_{q,\log(L/v)}(s)
        \left[J_q(v/L)+o(1)\right],\qquad
  J_q(t)=U_{\rd}(q,F)|w(t)|^r
                 \beta_{\rd}(q,t)|t\zeta(1+2it)|^a .
\]
Use the continuous extension to \(t=0\). As
\(|s-\mu_d|=O(\ell)\), the logarithmic derivative of the
density with respect to \(d\) is \(O(1)\) on \([0,\ell]\).
Hence the density and \(v^{-a}\) vary by a relative \(o(1)\)
on each interval, since \(H/R\to0\). Integrate in
\(d=\log(L/v)\), noting that \(A_X v^{-a}\,|dv|\)
becomes \(B_X e^{(a-1)d}\,dd\). Uniform additive errors
in the bracket cost \(o(\bJ)\). Any bounded interval of \(d\)
at the lower end costs \(O(B_X^*/\sqrt\ell)=o(\bJ)\).
Thus \(J_q(e^{-d})\) can be replaced by \(D(F)\) by joint
continuity at \((q_0,0)\).

There remains the interval \([0,R]\). It cannot be discarded
in general, since \(w_*\) may be much smaller than \(\log R\).
Its term in \eqref{eq:applylocal} is, by \eqref{eq:moving},
\[
    (D(F)+o(1)) p_{q,\ell}(s) B_X
                    \int_{\ell-\log R}^\ell e^{(a-1)d}\,dd .
\]
When \(|s-\mu_\ell|\le\sqrt\ell\log\ell\), the density at
\(\ell\) can be replaced inside the integral by \(p_{q,d}(s)\)
with relative error \(o(1)\), since \(\log R=O(\log\ell)\).
Otherwise both densities on this interval are smaller than
every inverse power of \(\ell\), and the replacement costs
\(o(\bJ)\) by \eqref{eq:lowerJ}. This completes the integral.
The error outside the sum in \eqref{eq:applylocal} is also
\(o(\bJ)\). Returning from \(M=Lm\) and using
\eqref{eq:cancel} gives
\begin{equation}\label{eq:localint}
 \EE f_1(T_X/L^c)
   =(I_{f_1}D(F)+o(1))\,L^{(q_0-1)^2-r_0c}
                          \int_0^\ell p_{q_0,d}(s)\,dd .
\end{equation}
The exponent in \(I_{f_1}\) may now be taken at \(r_0\) by
continuity.

\subsection{Two normal distribution functions}

Set
\[
  \Delta(c,\ell)=\GN((c-c_-)\sqrt{2\ell})
                    -\GN((c-c_+)\sqrt{\ell}).
\]
We claim, still for \(c_*\in[c_-,c_+]\), that
\begin{equation}\label{eq:grate}
           \int_0^\ell p_{q_0,d}(s)\,dd
                         =(1+o(1))\,\Delta(c,\ell)/\kappa .
\end{equation}
For relative precision on approaching either end from outside,
there is a useful exact integral. Put \(A=s-\ell/2\),
\(t=\ell+d\), and
\[
  z_d=\sqrt{2/t}\,(A-\kappa t),\qquad
  \wt z_d=\sqrt{2/t}\,(A+\kappa t).
\]
The standard normal densities at these two points are in
the ratio \(e^{4\kappa A}\). Differentiating in \(d\) thus gives
\[
 \frac{\partial}{\partial d}\big[\GN(z_d)-e^{4\kappa A}\GN(\wt z_d)\big]
                         =-\kappa\,p_{q_0,d}(s).
\]
In particular \(z_d\) is strictly decreasing,
\(z_0=(c-c_-)\sqrt{2\ell}\), \(z_\ell=(c-c_+)\sqrt\ell\), and
\[
 \kappa\int_0^\ell p_{q_0,d}(s)\,dd
     =\Delta(c,\ell)+e^{4\kappa A}\big[\GN(\wt z_\ell)-\GN(\wt z_0)\big].
\]
Since \(\wt z_d\gg\sqrt\ell\), the normal tail bound shows that
the extra term is
\(O((e^{-z_0^2/2}+e^{-z_\ell^2/2})/\sqrt\ell)\).
Let \(h\) be the distance from zero to \([z_\ell,z_0]\).
Then \(h=o(\sqrt\ell)\), and the length of this interval is
\(\gg\sqrt\ell\). Integrating the normal density over a
subinterval of length comparable to \(1/(1+h)\) near the
point closest to zero gives
\(\Delta(c,\ell)\gg e^{-h^2/2}/(1+h)\).
The relative error is \(O((1+h)/\sqrt\ell)=o(1)\), proving
\eqref{eq:grate}.

Squeeze \(\one_{\{x>1\}}\) between two piecewise linear
functions of the allowed type, differing only on
\([1-\eps,1+\eps]\). Their integrals \(I_{f_1}\) both tend
to \(1/r\) uniformly for \(r\) on compact sets in question.
This proves Theorem~\ref{th:ld} from the first two subsections.
Equations~\eqref{eq:localint} and \eqref{eq:grate} prove
\eqref{eq:gap} with \(D(F)\) in the coefficient whenever
\(c_*\in[c_-,c_+]\). There \(H(c,F)=D(F)+o(1)\)
by \eqref{eq:match}.

It remains to check the two open intervals outside this range.
If \(0<c_*<c_-\), the normal tail equivalent, obtained by
one integration by parts, gives
\[
   \Delta(c,\ell)\sim
        \frac{e^{-(c_--c)^2\ell}}{2(c_--c)\sqrt{\pi\ell}} .
\]
Indeed \((c_+-c)^2/2>(c_--c)^2\) for \(0<c<c_-\).
Now
\((q_0-1)^2-r_0c-(c_--c)^2=1-(1+c)^2\),
so \eqref{eq:gap} is \eqref{eq:ldreg} at \(q=1+c,\ b=0\).
If \(c_*>c_+\), we have
\[
   \Delta(c,\ell)\sim
        \frac{e^{-(c-c_+)^2\ell/2}}{(c-c_+)\sqrt{2\pi\ell}} .
\]
Here \((q_0-1)^2-r_0c-(c-c_+)^2/2=-(c+3/2)^2/2\),
using \(q_0^2=q_0+1\). This gives \eqref{eq:ldhigh}
at \(r=c+3/2,\ b=0\). The uniformity of
Theorem~\ref{th:ld} applies in both cases. This completes
the proof of Theorem~\ref{th:gap}.

%% file: shape.tex
\section{Paths conditioned on a large terminal value}\label{sec:shape}

We prove Theorems~\ref{th:localpath}, \ref{th:last}
and~\ref{th:clock}. It is
useful to keep a second view of the same path. On the scale
\(X^u\) a rapidly oscillating term can fill an interval of
values over an arbitrarily short range of \(u\). We describe
the closed graph and the time spent near those values.

\subsection{The distribution of the amplitude}

Let \(\mathcal E\) be the space of nonnegative continuous
functions on \([0,1]\) of supremum norm one, with the uniform
metric. There is a finite measure \(\xi_q\) on \(\mathcal E\)
such that
\begin{equation}\label{eq:xi}
 \int h_1\,d\xi_q=
     \lim_{H\to\infty}\frac1H\EE\left[M_{q,H}^r
               h_1\left(|Z_{q,H}|/M_{q,H}\right)\right]
\end{equation}
for every bounded continuous \(h_1\). As in \eqref{eq:nu}
set the integrand to zero if \(M_{q,H}=0\).
The image by evaluation at one is \(\nu_q\).

To see this, take the proof of \eqref{eq:nu} with
\(\bH(z)=\|z\|^r h_1(|z|/\|z\|)\) for bounded Lipschitz \(h_1\).
The paths there are continuous, and the same normalization
inequality works in the uniform metric. The finite measures on
the right of \eqref{eq:xi} are therefore Cauchy in bounded
Lipschitz distance, with errors uniform over functions of
supremum norm and Lipschitz constant at most one. Their masses
tend to the strictly positive mass of \(\nu_q\).
Normalize to probabilities. They are also Cauchy in Prokhorov
distance, by testing closed sets with
\((1-\dist(\cdot,A)/\eps)_+\) for closed \(A\). Completeness
for this distance on the complete separable space \(\mathcal E\)
gives the claimed measure. In particular for each \(0<u\le1\),
\begin{equation}\label{eq:amp}
       \int e(u)^r\,d\xi_q(e)=u^{(q-1)^2}
                                      \int e(1)^r\,d\xi_q(e).
\end{equation}
Indeed, use the Steinhaus moment calculation at the single
time \(u\) in place of one. In Lemma~\ref{lem:block} the
modulus at \(u\) is unaffected by the phase, giving the
left side as the factor \(U_{\st}\). On the other hand applying
\eqref{eq:reg} with cutoff \(X^u\) gives the right side.
Thus \(e(0)=0\) for \(\xi_q\)-almost every \(e\).

For a bounded measurable path \(z\) define
\[
  \Gamma(z)=\ol{\{(u,z(u)):0\le u\le1\}},\qquad
  \int h_2\,d\mathcal L_z=\int_0^1 h_2(u,z(u))\,du .
\]
Use the Hausdorff distance on compact sets in \([0,1]\times\C\)
and weak convergence of probability measures, identifying the
real line with its usual copy in \(\C\). In particular no
vertical segments are added at jumps. Write \(R_X=S_X/S(X)\)
under \eqref{eq:event}.

\begin{thm}\label{th:graph}
Theorem~\ref{th:localpath} holds also for the threshold
\(L^{c_X}\) with \(c_X\to c_*>0\), using \(c_*\) for \(c\)
in the limits. In the descriptions below use \(c=c_*\)
and the corresponding limiting \(q\) for this moving threshold.
In both formulations we have joint convergence with the
following limits of
\((\Gamma(R_X),\mathcal L_{R_X})\).
\begin{enumerate}[label=(\roman*)]
\item For Steinhaus take an amplitude \(e\) drawn from
\(\xi_q\) weighted by \(e(1)^r\) and normalized to a probability,
independently of \(t\). Above each \(u\), the limiting set is
the circle of radius \(e(u)/e(1)\). The limiting measure has
first marginal \(du\) and uniform angular distribution on
each circle.
\item For Rademacher when \(0<c\le c_+\), draw \(e\) in the
same way, independently of \(\theta,t\). For \(c<c_-\) these
are the variables of Theorem~\ref{th:localpath}(ii).
For \(c\ge c_-\), take \(t=0\) and use the same angular rule
with \(q=q_0\). Above each \(u\) the limiting set is the real
interval \([-d(u),d(u)]\), where
\[
                  d(u)=\frac{e(u)}{e(1)|\cos\theta|}.
\]
The limiting measure has first marginal \(du\), with conditional
law at \(u\) that of \(d(u)\cos\phi\) for a uniform angle
\(\phi\).
\item For Rademacher with \(c>c_+\), \(R_X\) itself converges
in law in the uniform norm to \(Y^0/Y^0(1)\) with the law in
\eqref{eq:Y0} weighted by \(|Y^0(1)|^r\) and normalized.
Take its graph and its occupation measure.
\end{enumerate}
All these limits are independent of the limiting normalized
excess. The convergence in Theorem~\ref{th:clock} is joint
with these statements, with the same \(\theta\).
The limiting uniform variable there is independent of the
other limiting observations.
\end{thm}

\subsection{Inserting a bounded observation}

We give details of the extension of the probability calculation
to paths. Use \(\Psi(z)=|z(1)|\) throughout this section.
For \(z\ne0\) put \(z^\circ=z/\|z\|\) and observe the triple
\begin{equation}\label{eq:object}
   \mathcal O_X(z)=
         \big(\Gamma(z^\circ),\mathcal L_{z^\circ},
                   (z^\circ(1+v/L))_{-B\le v\le0}\big).
\end{equation}
Use bounded Lipschitz distance for measures, and the supremum
norm on the third entry. We may include additional coordinates
given by any uniformly Lipschitz maps of \(z^\circ\), in
particular \(z^\circ\) itself or a minimum over a prescribed
interval. Work with bounded measurable paths. Along any
sequence of \(X\)'s the continuous paths and the exact sums
and their rescalings used in convergence in law lie in a
common closed separable subspace. Indeed for each \(X\) the
exact sums lie in the finite-dimensional span of the functions
\(X^{-u/2}\one_{\{X^u\ge n\}}\) with \(1\le n\le X\).
This applies also to the continuously distributed phases.

Let \(g\) be a bounded nonnegative Lipschitz function of the
observation. Both the graph and occupation measure maps above
are Lipschitz with respect to the uniform distance between their
inputs, by taking the same \(u\) in the two paths. Moreover
\[
     \|z^\circ-(z')^\circ\|
                 \le\frac{2\|z-z'\|}{\max(\|z\|,\|z'\|)} .
\]
Thus multiplying either \(\bH_M(z)\) of \eqref{eq:test} or
\(\Psi(z)^r\) by \(g(\mathcal O_X(z))\) still gives
\eqref{eq:H} uniformly in \(X,M\), putting the product equal
to zero at \(z=0\).

Consequently \eqref{eq:partition} applies with this multiplier.
In Proposition~\ref{prop:local} the corresponding factor on
the right is \(g(\mathcal O_X(V_I^\theta))\) inside the angular
moment. Indeed the multiplier is unchanged by positive radial
scaling. The bounds on \(K\) used in that proof still hold.
For a change in the angle use \eqref{eq:H} on the rotated
paths and \(\|T_\theta z-T_{\theta'}z\|\le2|\theta-\theta'|\|z\|\).
This also applies when the real projection has very small norm.
For changes in the log radius the multiplier is constant.
Thus the smoothing and integration are valid with the same
precisions. Where the multiplier appears we use bounded
Lipschitz tests to determine convergence in law. The subsequent
division by the terminal value is justified once this value
of the normalized limiting path is nonzero almost surely.

\subsection{Approximation in the uniform metric}

A direct use of \(D_X\) as a multiplier would encounter a
discontinuity at paths touching zero. We first approximate
the distribution of the whole path in a metric that controls
small uniform perturbations. Take the threshold \(L^{c_X}\)
with \(c_X\to c_*>0\) throughout. The choice
\(c_X=c+b/\sqrt\ell\) covers \eqref{eq:event}.
Use \(q=1+c_X\) for Steinhaus and \(q=q_*(c_X)\) for
Rademacher, and let \(Q=\lim q\).

Consider first Steinhaus, or signs with \(c_*\le c_+\).
We give a model for the conditional distribution of
\(S_X^\circ=S_X/\|S_X\|\). Use a parameter \(h_0\) large
and fixed for the moment. Independently draw the following
three variables.
\begin{itemize}
\item Choose \(Z=Z_{Q,h_0}\) from \eqref{eq:nu} with law
weighted by \(|Z(1)|^{2Q}\) and normalized. Its normalizing
constant divided by \(h_0\) tends to
\(\int v^{2Q}\,d\nu_Q(v)>0\).
\item Let \(\theta\) have density proportional to
\(p_\iota(\theta)^{2Q}\) on \([0,2\pi]\), with
\(p_{\st}(\theta)=1,\ p_{\rd}(\theta)=2|\cos\theta|\).
\item In the ranges of \eqref{eq:reg} at \(Q\), take
\(\tau=Lt\) with the frequency density in
Theorem~\ref{th:localpath} at \(Q\). For signs with
\(c_*\in[c_-,c_+]\), take \(\tau=L e^{-d}\) with density for
\(d\) on \([0,\ell]\) proportional to
\begin{equation}\label{eq:densitytime}
           p_{q_0,d}(s),\qquad s=(1+c_X)\ell .
\end{equation}
\end{itemize}
Form the path
\begin{equation}\label{eq:model}
 W_X(u)=e^{i(\theta+(u-1)\tau)}Z(u)/Z(1),
 \qquad
 \mathcal W_X=
   \begin{cases}
     W_X^\circ,&\text{Steinhaus},\\
     (\Re W_X)^\circ,&\text{Rademacher}.
   \end{cases}
\end{equation}
Both denominators in this construction are nonzero almost
surely. We claim that for \(g\) with values in \([0,1]\)
and Lipschitz constant at most one on the unit sphere of
paths,
\begin{equation}\label{eq:couple}
 \lim_{h_0\to\infty}\limsup_{X\to\infty}\sup_g
 \left|\EE\big[g(S_X^\circ)\mid |S(X)|>L^{c_X}\big]
                      -\EE g(\mathcal W_X)\right|=0 .
\end{equation}

\subsubsection*{A fixed length calculation}

Here are details on retaining the oscillation in this claim.
Once \eqref{eq:applylocal} has been used with the multiplier
\(g(z^\circ)\), the only interval calculation needed is for
the test
\[
             \bH(z)=|z(1)|^r g(z^\circ),
\]
of uniformly bounded constant in \eqref{eq:H}. Use a long
admissible interval \(I\) as in Lemma~\ref{lem:block}, with or
without the extra uniform angle. Denote its length by \(H_1\).
In \eqref{eq:add} use pieces of length \(h_0\), starting with
a grid translated by a uniform amount in \([0,h_0]\). Merge
each end remainder with the adjacent piece and then omit
the two end pieces. Their expected cost is
\(O_{h_0}(\EE|P(\inf I)|^r)\) by Minkowski and
\eqref{eq:PMs}, \eqref{eq:away}. Averaging the sum on a
translated grid converts it to the integral in the left
endpoint \(v\) against \(dv/h_0\) over \(I\), up to the same
boundary cost. Indeed, for any bounded measurable \(a_1\) on
\(I\), extended by zero,
\[
  \frac1{h_0}\int_0^{h_0}\sum_{j\in\Z}a_1(x+jh_0)\,dx
                      =\frac1{h_0}\int_I a_1(v)\,dv .
\]
Apply this to the expectation on \([v,v+h_0]\), using the
weight of \eqref{eq:UX} up to the ends of these pieces.
The grids differ from the retained pieces in only a bounded
number of terms.
The additivity error is
\(O(h_0^{-\delta}H_1\EE|P(\inf I)|^r)\) on bounded ranges
of \(\sup_{I}|\tau|/L\), with the same bound after averaging.

For fixed \(h_0\), divide by \(|P(v)|\) under \(\Qt_v\)
as in Lemma~\ref{lem:block}. On the piece the limit calculation
keeps the modulation \(e^{i(u-1)v}\) exactly. After removing
\(|w(v/L)|^r\EE|P(v)|^r\), the expectation is
\begin{equation}\label{eq:fixedlaw}
     \EE|Z(1)|^{2Q}\ \EE_{\rm unif} p_\iota(\theta)^{2Q}
           \cdot \EE_{Z,\theta}g(\mathcal W_X|_{\tau=v})+o(1).
\end{equation}
In the first expectation \(Z=Z_{Q,h_0}\) has its original
law, and the last expectation uses the biased variables in
\eqref{eq:model}. Indeed, the uniform angle absorbs the
arguments of the weight, the modulation at one and \(Z(1)\).
The terminal power supplies exactly the two biases.

For uniformity in \(g\), the operations of modulation, rotation
and taking twice the real part have uniformly bounded operator
norms. Variation of a rotation angle costs at most its change
times the norm before projection, up to a factor two. Hence
after composition with \(\bH\) the tests on the unmodulated
paths and angles are uniformly bounded and equicontinuous
on bounded sets. Weak convergence in
Proposition~\ref{prop:ratio} gives convergence of expectations
uniformly over this family by truncating the norms, restricting
to a compact set of high probability and using a finite
uniform approximation there. The higher moments in that
proposition bound the tails. This also allows the terminal
power to have exponent \(r\to 2Q\). For signs without an extra
angle we use the joint phase assertion of that proposition,
which applies when \(v\to\infty\). This proves
\eqref{eq:fixedlaw} even for a varying test. In particular
the oscillation is integrated in \(v\) without replacing its
phase by a value at the start of a long interval.

\subsubsection*{Summing the pieces}

Apply \eqref{eq:fixedlaw} in the proof of
Section~\ref{sec:prob}. On a fixed compact range of \(v/L\)
away from zero in \eqref{eq:reg}, the local probability weights
\(p_{q,d}(s)\) agree up to a relative \(o(1)\). Formula
\eqref{eq:fixedlaw} is integrated against
\(|w(v/L)|^r \EE|P(v)|^r\,dv/h_0\). After putting \(t=v/L\),
the density apart from a common scalar converges uniformly to
the density proportional to that of Theorem~\ref{th:localpath}.
The omitted ranges cost an arbitrarily small proportion as
in Section~\ref{sec:regular}, also for \(g\le1\). This
includes a neighbourhood of zero for Steinhaus by
\eqref{eq:single}.

For signs with \(c_*\in[c_-,c_+]\), the terms on \([R,L]\)
are integrated as in \eqref{eq:transdensity} and
\eqref{eq:localint}, with
\[
  U_{\rd}(q,F)\quad\text{replaced by}\quad
  \frac{\EE|Z_{Q,h_0}(1)|^{2Q}}{h_0}
       \EE_{\rm unif}p_{\rd}(\theta)^{2Q}
       \cdot\EE_{Z,\theta}g(\mathcal W_X|_{\tau=v}).
\]
Here \(Q=q_0\). The interval \([0,R]\) can have substantial
mass. Its density in \eqref{eq:applylocal} is \(p_{q,\ell}(s)\),
and there is no extra angle. Apply the proof of
\eqref{eq:moving} with \(W_0=R\) to its moment with the
multiplier. The initial small range there costs \(o(A_X I(R))\).
On the remaining dyadic intervals the subdivision lengths
tend uniformly to infinity, and the unrotated version of
\eqref{eq:fixedlaw} gives the same replacement as above.
The errors here are bounded by
\((O(h_0^{-\delta})+o(1))A_X I(R)\), including the missing
parts of the integral on \([1,R]\). After multiplying by
\(p_{q,\ell}(s)\) their scale is \(O(\bJ)\) before the
small factor, by the comparison in Section~\ref{sec:prob}.
There the replacement of \(p_{q,\ell}(s)\) by \(p_{q,d}(s)\)
holds in integrated absolute error, and is thus still valid.
Since \(\bJ\) uses the moving order, all the other discarded
parts remain negligible by \eqref{eq:lowerJ}. The cancellation
\eqref{eq:cancel} gives exactly \eqref{eq:densitytime}.

In either case, after removing the common scalar factors for
the unmarked probability, the errors from subdividing are
\(O(h_0^{-\delta})+o(1)\) on each retained range, and
\(\EE|Z_{Q,h_0}(1)|^{2Q}/h_0\to\int v^{2Q}\,d\nu_Q(v)\).
The test squeeze after \eqref{eq:grate} applies uniformly
for \(0\le g\le1\). One may first fix the two scalar cutoff
functions, take \(X\) to infinity, then \(h_0\) to infinity
and finally make the cutoff error arbitrarily small. The
unmarked constants are strictly positive. This proves
\eqref{eq:couple}.

\subsection{Consequences for the path}

We work along any sequence \(X\to\infty\). On the common
complete separable path space described above, if the difference
of expectations for the tests in \eqref{eq:couple} is at most
\(\eps^2\), the closed-set test used for \eqref{eq:xi} gives
Prokhorov distance at most \(\eps\). The coupling theorem
of Strassen and Dudley \cite{Str65,Dud} then gives a coupling
in which the uniform distance exceeds \(2\eps\) with probability
at most \(2\eps\). Consequently we may take \(h_0=h_0(X)\to\infty\)
sufficiently slowly in \eqref{eq:couple} so that
\[
          \|S_X^\circ-\mathcal W_X\|\to0
                      \quad\text{in probability}
\]
under a coupling of the conditional and model laws. The
coupling may include the model variables by conditioning
on \(\mathcal W_X\).

In the case of \eqref{eq:densitytime} the normalized density
is \(O(1/w_*)=o(1)\) uniformly. Indeed, by
\eqref{eq:cancel} it equals
\(B_X e^{(a-1)d}p_{q,d}(s)/\bJ\), so use \eqref{eq:lowerJ}.
Hence both \(d\) and \(\ell-d\) tend to infinity in probability.
It follows that \(\tau/L\to0\) in this case.
In all cases of \eqref{eq:model}, \(|\tau|\to\infty\) in
probability. At fixed \(h_0\), \(Z/Z(1)\) has a fixed law
on continuous paths. As \(h_0\to\infty\), its norm is tight
because by \eqref{eq:xi} the amplitude
\(e=|Z|/\|Z\|\) converges in law to the distribution weighted
by \(e(1)^{2Q}\) there. Thus
\(\|Z/Z(1)\|=1/e(1)\) has a finite limiting law. In particular
the terminal modulus of \(\mathcal W_X\) is bounded away
from zero in probability, since it is at least
\(e(1)|\cos\theta|\). We can pass to paths divided by their
terminal values with an error tending to zero in probability
in uniform distance.

We spell out the limiting observations. For continuous \(z\)
and \(|\tau|\to\infty\), the graph of \(e^{i\tau u}z(u)\)
approaches the circles of radius \(|z(u)|\). Every point of
those circles is attained up to a time error \(2\pi/|\tau|\)
and a value error bounded by the modulus of continuity of
\(z\) at that scale. Conversely the graph lies in the set.
Divide \([0,1]\) into periods with at most one remainder.
Freezing the time and \(z\) at the start of each period costs
\(o(1)\) for bounded Lipschitz tests of the occupation measure
and gives uniform angular averaging. These estimates are
uniform on compact families of \(z\), also after a constant
rotation. Projection to the real part gives the intervals
and the real projections of the angular laws.

At \(u=1+v/L\), for \(-B\le v\le0\), the ratio
\(Z(u)/Z(1)\) tends uniformly to one in probability at fixed
\(h_0\). The phase of \(W_X\) apart from this ratio is exactly
\(\theta+v\tau/L\). All these convergences apply with \(h_0(X)\)
growing sufficiently slowly, by a diagonal choice for integer
\(B\). After terminal division, the circles have radii
\(e(u)/e(1)\), and the real intervals have half lengths
\(e(u)/(e(1)|\cos\theta|)\). This proves the claimed path
limits for the cases of \eqref{eq:model}.

For Rademacher with \(c_*>c_+\), use case (iii) of
Proposition~\ref{prop:local} as at the start of
Section~\ref{sec:prob}, with the multiplier \(g(z^\circ)\).
Now \eqref{eq:divide} and \eqref{eq:realweak} give the law
of \((Y^0)^\circ\) weighted by \(|Y^0(1)|^{2Q}\) and
normalized. Frequencies above \(R\) are negligible by
\eqref{eq:H}. Terminal division is again continuous almost
surely under the limiting law. The local ratios converge
to one by continuity of the limiting path at one. This proves
the remaining path assertion of Theorem~\ref{th:graph}.
Also the limiting normalized ratio is positive on some random
interval ending at one. Given \(\eps>0\), its minimum exceeds
\(1/2\) on a fixed interval of positive length ending there
with probability \(>1-\eps\). Uniform convergence in law
proves the tightness assertion of Theorem~\ref{th:last}.

\subsection{Locating the last change of sign}

Return to Rademacher with \(0<c_*\le c_+\). In the coupling,
for every fixed \(A_1>0\),
\begin{equation}\label{eq:firstzero}
 \sup_{0\le y\le A_1}
 \left|R_X(1-y/\tau)-
            \frac{\cos(\theta-y)}{\cos\theta}\right|\to0
                         \quad\text{in probability}.
\end{equation}
Use this on \(\tau\ge A_1\), an event of probability tending
to one. The assertion follows as for the local ratios, since
\(Z(1-y/\tau)/Z(1)\to1\) uniformly at each fixed \(h_0\).
Take the same slow diagonal choice as above. The cosine ratio
starts positive and has its first zero at \(\alpha(\theta)\).
Except on an event of arbitrarily small probability, the
angles stay a positive distance from the zeros of \(\cos\),
so \(\alpha(\theta)\) stays away from zero and \(\pi\).
For small \(\eps>0\) the ratio is then bounded below by
a positive constant on \([0,\alpha(\theta)-\eps]\), and
bounded above by a negative constant at \(\alpha(\theta)+\eps\).
This gives
\[
           \tau D_X-\alpha(\theta)\to0
                       \quad\text{in probability}.
\]
It does not require the infimum in the definition of \(D_X\)
to be attained. Using \eqref{eq:firstzero} once more at
\(y=z\tau D_X\) for \(0\le z\le B\) proves
\eqref{eq:clock}, jointly with the preceding limits.
For \(c_*<c_-\), \(\tau=Lt\) gives the limit of \(LD_X\)
in Theorem~\ref{th:last}.

For \(c_*\in[c_-,c_+]\), the difference
\(\log(1/D_X)-(\ell-d)\) is tight by the same calculation,
since \(\alpha(\theta)>0\) almost surely. By the exact integral
in Section~\ref{sec:prob}, the distribution function of
\(\ell-d\) is uniformly within \(o(1)\) of \(P_X\). Indeed
the correction for any subinterval is bounded by
\(O(e^{-h^2/2}/\sqrt\ell)\) with \(h\) as in that calculation,
since both normal arguments are between \(z_\ell,z_0\).
The density bound \(O(1/w_*)\) shows that the perturbation
by a tight variable has no effect on the distribution function
up to \(o(1)\) uniformly. Applying the continuous distribution
function of \(\ell-d\) to \(\ell-d\) itself gives a uniform
variable independent of \(Z,\theta\). Thus
\(P_X(\log(1/D_X))\) differs from this variable by a quantity
tending to zero in probability. This proves \eqref{eq:lawclock}
and the independence in the joint limit.

Take \(c_X=c+b/\sqrt\ell\) with \(c\) in the closed gap. By
\eqref{eq:cdf}, \(z_d\) in \eqref{eq:densitytime} has the
law, up to \(o(1)\) in distribution function, of a standard
normal restricted to \([z_\ell,z_0]\). At \(c_-\) the upper
limit is \(\sqrt2 b\), and at \(c_+\) the lower limit is \(b\).
The other bounds go to the corresponding infinities.
In particular \(d/\ell\to \rho_c\) in probability, and
\[
 \frac{\ell-d-(1-\rho_c)\ell+b\sqrt\ell/\kappa}{\sqrt\ell}
              = \frac{\sqrt{(1+d/\ell)/2}}{\kappa}\,z_d .
\]
This proves \eqref{eq:last}. For the exterior approaches,
use the moving \(q\) and its density as above. At the left
end \(\mu_0=s\), and after the change of variable \(x=(1-a)d\)
the weight is proportional to \(e^{-x}p_{q,d}(s)\).
Here \(1-a\sim2\kappa\delta_X\). For fixed \(x\) we have
\(d=o(\sqrt\ell)\) and \(p_{q,d}(s)/p_{q,0}(s)\to1\).
The ratio is bounded everywhere. At the right end use
\(x=(a-1)(\ell-d)\), with \(a-1\sim\kappa\delta_X\)
and \(\mu_\ell=s\), and divide by \(p_{q,\ell}(s)\).
The same domination applies. Both rescaled ranges increase
to the positive half-line. Dominated convergence and the
tight perturbation prove \eqref{eq:leftExp} and
\eqref{eq:rightExp}.

\subsection{The excess above the threshold}

Apply the same proof at \(\lambda L^{c_X}\) for fixed
\(\lambda\ge1\), replacing \(c_X\) by
\(c_X+(\log\lambda)/\ell\). The limiting \(Q\), the angles
and the amplitude laws are unchanged. In the regimes of
\eqref{eq:reg} and \eqref{eq:high}, Theorem~\ref{th:ld} gives
a tail ratio tending to \(\lambda^{-2Q}\) by varying \(b\)
from zero to \(\log\lambda\) at the moving order.
For \eqref{eq:densitytime} the shift in \(s\) changes the
density before normalization by a factor
\[
  \exp\left(-\frac{2(s-\mu_d)\log\lambda+(\log\lambda)^2}
                         {\ell+d}\right),\qquad q=q_0 .
\]
This is bounded and tends to one in probability under the
original normalized density. Indeed \(|s-\mu_d|>\eps\ell\)
costs exponentially little in \(\ell\), whereas the normalizing
integral is at least \(\exp(-o(\ell))\) by the proof of
\eqref{eq:grate}. Thus the two normalized densities have
total variation distance tending to zero. In particular we
can keep the original \(P_X\). The ratio of probabilities
tends to \(\lambda^{-r_0}\) by \eqref{eq:localint} and
the indicator squeeze. Testing the joint observations at
each such level proves the stated independence and finishes
the proofs of the conditional laws.

%% file: integers.tex
\section{Checks by integer counts}\label{sec:integers}

The formulas at integral orders can be compared with the
arithmetic and geometric factors of
\cite[Theorems 3 and 4]{HNR} and \cite[Theorems 1 and 4]{HL}.
We give details for the ordinary moments of signs, in particular
to fix the scale of the volume. This calculation uses no
asymptotic for nonintegral moments.

\subsection{The edges of a complete graph}

Let \(k\ge3\) be an integer and \(m=\binom k2\).
Use \(k\) vertices and one nonnegative variable \(y_{ij}\)
per unordered pair, writing \(y_{ji}=y_{ij}\). Define
\[
  s_i=\sum_{j\ne i}y_{ij},\qquad
  B_k=\prod_p\left[(1-1/p)^m
       \sum_{\substack{0\le j\le k\\ j\ {\rm even}}}
                           \binom kj p^{-j/2}\right].
\]
In the change of variables to \(s_1,\ldots,s_k\), eliminate
the three edges of the triangle on \(1,2,3\) and the edges
\(1j\), \(4\le j\le k\). The determinant has absolute value
two by expansion on the last vertices. Denote by \(V(s)\)
one half of the volume in the remaining \(m-k\) variables
for which all edges, including the eliminated ones, are
nonnegative. In dimension zero use counting measure. Then
\begin{equation}\label{eq:kcount}
            \EE S(X)^k\sim
                2^k B_k V(1,\ldots,1) L^{m-k}.
\end{equation}
This is the ordinary moment theorem of \cite{HNR}, with
the volume specified in these coordinates.

The point with all edges \(1/(k-1)\) shows strict positivity
of the volume at \((1,\ldots,1)\). Also \(V\) is continuous
there by dominated convergence. The free variables stay in a
bounded box nearby and no edge coordinate is identically zero
on the central affine space. The exceptional boundary thus
has measure zero. The same argument applies when one also
restricts an edge to be small, at continuity values of the
added threshold.

Expand the moment. For a surviving tuple each prime belongs
to an even nonempty set of the \(k\) integers. Collect the
primes belonging to a pair into \(x_{ij}\), and those belonging
to each even set \(A\) of size at least four into \(d_A\).
These variables are squarefree and pairwise coprime. Fix the
\(d_A\)'s with these properties. Write
\(D_i=\prod_{A\ni i}d_A\). The conditions on the edge variables
are
\[
            y_{ij}=\log x_{ij}\ge0,\qquad
                   s_i\le T_i=L-\log D_i .
\]
Ignoring integrality, the volume in the \(x_{ij}\) is
\begin{align}
  \int_{0\le s_i\le T_i}e^{\sum_i s_i/2} V(s)\,d\mathbf s
  &\sim 2^k V(1,\ldots,1) X^{k/2}L^{m-k}
                         \prod_A d_A^{-|A|/2}.\label{eq:kvol}
\end{align}
Indeed \(\sum y_{ij}=\sum_i s_i/2\). Set \(s_i=T_i-v_i\)
and use the homogeneity of \(V\) of degree \(m-k\) with
dominated convergence against \(e^{-\sum_i v_i/2}\).
The same argument if all \(T_i\) are increased by a fixed
\(h\) multiplies the main term by \(e^{kh/2}\).

For the lattice count first restrict to \(y_{ij}\ge\eps L\).
On boxes of fixed side length \(\Delta>0\) in the \(y\)
coordinates the density among integer \(x\)'s is uniformly
\[
 c(d)+o(1),\qquad c(d)=
 \prod_{p\mid\prod_A d_A}(1-1/p)^m
 \prod_{p\nmid\prod_A d_A}(1-1/p)^m(1+m/p).
\]
For a fixed finite set of primes this follows from the Chinese
remainder theorem, since the lengths of the intervals in \(x\)
tend uniformly to infinity. For larger primes a forbidden square
divisor or a common divisor of two variables has total cost
\(O_{k,\Delta}(\sum_{p>P}p^{-2})\) in proportion to box volume,
with \(P\) above the primes in the fixed \(d_A\)'s. Indeed
the number of multiples of \(b\) in an interval
\([x,e^\Delta x]\) is \(O_\Delta(x/b)\) by counting from 1.
The boxes at the cutoff are bounded by changing all \(T_i\)
by \(\pm(k-1)\Delta\).

The count omitted at small edge coordinates is bounded using
boxes of side one in the logarithms. The count on each is
at most a constant times its volume in the original coordinates,
also for the first box starting at 1. Thus use
\(T_i+(k-1)\) in \eqref{eq:kvol} and the extra restriction
\(y_{ij}\le\eps L+O(1)\) for some edge. Its relative volume
tends to zero as \(\eps\to0\) after \(X\to\infty\), by the
boundary observation for the central fibre. This estimate
also covers boxes meeting the artificial cut at \(\eps L\).
Letting \(\Delta\to0\) and \(\eps\to0\) proves the count at
fixed \(d\) with density \(c(d)\).

The same unit boxes without a sieve give the uniform majorant
\[
             O_k\left(X^{k/2}(1+L)^{m-k}
                                  \prod_A d_A^{-|A|/2}\right)
\]
by bounding \(V\) on the enlarged box in \(s\). This allows
summation over the \(d_A\)'s, since \(|A|\ge4\).
The resulting product of densities and weights is \(B_k\)
because at each prime the extra choices are exactly the sets \(A\).
This proves \eqref{eq:kcount}.

For \(k=3\) we have \(V(1,1,1)=1/2\), giving
\eqref{eq:third}. For \(k=4\), opposite edges on the central
fibre have equal values. The two free coordinates form a
triangle of area \(1/2\). Hence \(V(1,1,1,1)=1/4\) and the
coefficient of \(L^2\) is \(4B_4\). More generally for every
integer \(k\ge4\), \eqref{eq:kcount} identifies the ordinary
moment of the real profile with \(r=k\),
\[
             \EE Y^0(1)^k
                  =2^k e^{-\gn\binom{k}{2}} V(1,\ldots,1).
\]
Use the sum of the two one-sided constants for even \(k\)
and their difference for odd \(k\). The arithmetic product
cancels by \eqref{eq:C0}.

For clarity about the comparison, in the preprint version
of \cite{HL}, their moment index is \(k/2\) in our notation
for even \(k\). Formula (14) has \(e^{2s_j}\) in each variable,
while the substitution \(s_j\mapsto s_j/L\) on p.~20, with
\(L=\log x\), gives \(e^{s_j}\). In the coordinates above the
two choices evaluate the density at \((2,\ldots,2)\) and
\((1,\ldots,1)\), respectively. Indeed its multivariate
Laplace transform is the product of \((z_i+z_j)^{-1}\)
over the pairs, by changing back to the edge variables.
Their ratio is \(2^{m-k}\) by homogeneity. The count uses
\((1,\ldots,1)\), as in the substitution on p.~20.

\subsection{The fourth moment for phases}

Ayyad, Cochrane and Zheng \cite[Theorem 3, (10)]{ACZ}
give the count below with an explicit second term of order
\(X^2\) and a power saving in the remainder. For the leading
term in the Steinhaus check, reduce a ratio equality to
the same lowest terms. This gives
\[
       X^2\EE|S(X)|^4
             =2\sum_{m\le X}\varphi(m)\lfloor X/m\rfloor^2
                         -\lfloor X\rfloor^2 ,
\]
where \(\varphi\) is Euler's totient. Indeed for \(m>1\) there
are \(2\varphi(m)\) coprime ordered pairs of maximum \(m\),
and only one for \(m=1\). Replacing the floors costs \(O(X^2)\).
Using \(\varphi(m)/m=\sum_{d\mid m}\mu(d)/d\) gives the familiar
coefficient \(12/\pi^2\) of \(X^2 L\). Since
\[
   \beta_{\st}(2)=e^{4\gn}\frac6{\pi^2},\qquad
   \int_\R |w(t)|^4\,dt=\frac1{4\pi^3},
\]
we get the check \(\int v^4\,d\nu_2(v)=8\pi^3e^{-4\gn}\)
for the common measure in \eqref{eq:nu}.

%% file: high.bbl
\begin{thebibliography}{99}
\small
\bibitem{Ay2} M. Aymone,
\emph{Sign changes of the partial sums of a random multiplicative function II},
C. R. Math. Acad. Sci. Paris \textbf{362} (2024), 895--901.
\doi{10.5802/crmath.615}. Locators refer to \arxiv{2303.14682v3}.

\bibitem{Ay3} M. Aymone,
\emph{Sign changes of the partial sums of a random multiplicative function III: Average},
Bull. Soc. Math. France \textbf{153} (2025), 1003--1013.
\doi{10.24033/bsmf.2915}. Locators refer to \arxiv{2409.19845v4}.

\bibitem{AHZ} M. Aymone, W. Heap and J. Zhao,
\emph{Partial sums of random multiplicative functions and extreme values of a model
for the Riemann zeta function}, J. Lond. Math. Soc. (2) \textbf{103} (2021), 1618--1642.
\doi{10.1112/jlms.12421}. Locators refer to \arxiv{2006.02754v1}.

\bibitem{ACZ} A. Ayyad, T. Cochrane and Z. Zheng,
\emph{The congruence \(x_1x_2\equiv x_3x_4\pmod p\), the equation
\(x_1x_2=x_3x_4\), and mean values of character sums},
J. Number Theory \textbf{59} (1996), 398--413. \doi{10.1006/jnth.1996.0105}.
\href{https://www.math.ksu.edu/~cochrane/research/xyuvmodp.pdf}{Author text}.

\bibitem{Dud} R. M. Dudley,
\emph{Distances of probability measures and random variables},
Ann. Math. Statist. \textbf{39} (1968), 1563--1572.
\doi{10.1214/aoms/1177698137}.

\bibitem{DPC} B. Durkan and A. Pearce-Crump,
\emph{A sharp almost sure upper bound for partial sums of random multiplicative
functions}, \arxiv{2607.29429v3}.

\bibitem{FS} C. Fefferman and E. M. Stein,
\emph{Some maximal inequalities}, Amer. J. Math. \textbf{93} (1971), 107--115.
\doi{10.2307/2373450}.

\bibitem{FMN} V. F\'eray, P.-L. M\'eliot and A. Nikeghbali,
\emph{Mod-\(\phi\) Convergence: Normality Zones and Precise Deviations},
Springer, 2016. \doi{10.1007/978-3-319-46822-8}.
Locators refer to \arxiv{1304.2934v4}.

\bibitem{Haf} Y. Hafouta, \emph{A few notes on the asymptotic behavior of
Rademacher random multiplicative functions}, \arxiv{2509.19067v5}.

\bibitem{Har} A. J. Harper,
\emph{Moments of random multiplicative functions, I: Low moments, better
than squareroot cancellation, and critical multiplicative chaos},
Forum Math. Pi \textbf{8} (2020), e1.
\doi{10.1017/fmp.2019.7}. Locators refer to \arxiv{1703.06654v1}.

\bibitem{Har2} A. J. Harper,
\emph{Moments of random multiplicative functions, II: High moments},
Algebra Number Theory \textbf{13} (2019), 2277--2321.
\doi{10.2140/ant.2019.13.2277}. Locators refer to \arxiv{1804.04114v1}.

\bibitem{HNR} A. J. Harper, A. Nikeghbali and M. Radziwi\l\l,
\emph{A note on Helson's conjecture on moments of random multiplicative functions},
in \emph{Analytic Number Theory}, Springer, 2015, 145--169.
\doi{10.1007/978-3-319-22240-0_11}. Locators refer to \arxiv{1505.01443v1}.

\bibitem{HL} W. P. Heap and S. Lindqvist,
\emph{Moments of random multiplicative functions and truncated characteristic polynomials},
Q. J. Math. \textbf{67} (2016), 683--714.
\doi{10.1093/qmath/haw026}. Locators refer to \arxiv{1505.03378v1}.

\bibitem{HNVW} T. Hyt\"onen, J. van Neerven, M. Veraar and L. Weis,
\emph{Analysis in Banach Spaces, Vol. I: Martingales and Littlewood--Paley Theory},
Springer, 2016. \doi{10.1007/978-3-319-48520-1}.

\bibitem{PoulyCritical} B. Pouly, \emph{Joint limits and large values of
Rademacher multiplicative sums}, Zenodo (2026).
\doi{10.5281/zenodo.25207748}.

\bibitem{PoulyTilt} B. Pouly, \emph{Real moments, large deviations and
signs of Rademacher multiplicative sums}, Zenodo (2026).
\doi{10.5281/zenodo.25207759}.

\bibitem{Str65} V. Strassen,
\emph{The existence of probability measures with given marginals},
Ann. Math. Statist. \textbf{36} (1965), 423--439.
\doi{10.1214/aoms/1177700153}.

\bibitem{Ver} W. Verreault,
\emph{Almost sure upper bound for sums of random multiplicative functions and critical chaos},
\arxiv{2608.21354v2}.
\end{thebibliography}
